\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=18pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{24,44,65}
\definecolor{sea}{RGB}{5,94,89}
\definecolor{clay}{RGB}{156,62,37}
\hypersetup{pdftitle={Cancellation of tensor direct sums over infinite and finite fields},pdfauthor={David Ganz},pdfsubject={Multilinear algebra and tensor restriction},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Rr}{\longrightarrow}
\newcommand{\ot}{\otimes}
\newcommand{\ten}{\bigotimes}
\newcommand{\ds}{\oplus}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\nr}[1]{\lVert #1\rVert}
\newcommand{\opn}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Dt}{D_{\mathrm{ctr}}}
\newcommand{\Di}{D_{\mathrm{iso}}}
\newcommand{\Db}{D_{\bullet}}
\newcommand{\col}[2]{\begin{bmatrix}#1\\#2\end{bmatrix}}
\newcommand{\bmat}[4]{\begin{bmatrix}#1&#2\\#3&#4\end{bmatrix}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Cancellation of tensor direct sums\\[4pt] over infinite and finite fields\par}
\medskip
{\large David Ganz\par}
\end{center}

\begin{abstract}
Write $S\to T$ if independent linear maps on the factors take $S$ to $T$. We determine when $S\oplus C\to T\oplus C$ implies $S\to T$ for all tensors of a given order at least two. This holds exactly when the field is infinite or the order is two.

Over a finite field, in every order at least three, we characterize the extension degrees at which cancellation can fail for a single comparison defined over the base field. The possible sets are exactly the finite sets closed under taking positive divisors. The construction combines prescribed eigenspaces with two counting arguments over the base field.

For complex tensors we measure the least Hilbert norm error under local contractions or local isometries. Returning a direct summand can improve this error by a factor of at most $\sqrt{r+1}$, where $r$ is the smallest one-site flattening rank of the summand. The constant is sharp for each order and rank. For scalar data we also determine the optimal tradeoff between dimension, norm and error.

The common identity couples local transfer functions by requiring the product of their parameters to be one.
\end{abstract}

\clearpage
\tableofcontents
\clearpage
\section{The cancellation question}\label{sec:intro}

Suppose that we can perform a desired multilinear conversion if we are also allowed to operate on a second tensor. The second tensor occupies a separate subspace at each site. We may mix the two subspaces, but the output must contain exactly the same second tensor and no mixed terms. Can we perform the conversion without it?

Consider the two equalities
\begin{align}
 T&=(A_1\ot\cdots\ot A_d)S,\label{eq:plain}\\
 T\ds C&=(M_1\ot\cdots\ot M_d)(S\ds C).\label{eq:aug}
\end{align}
Here $S,T,C$ belong to the tensor products of the spaces $U_i,V_i,W_i$, respectively, indexed by $1\le i\le d$. All spaces in these equations are finite dimensional over a common field $k$. The map $A_i$ goes from $U_i$ to $V_i$, and $M_i$ goes from $U_i\ds W_i$ to $V_i\ds W_i$. We take $d\ge2$. In \eqref{eq:aug} the direct sums use the two canonical inclusions of entire tensor products. The tensor $S\ds C$ vanishes on all mixed blocks. So must the output on the right.

Equation \eqref{eq:plain} is a \emph{restriction} of $S$ to $T$. Write $S\Rr T$ when the equation has a solution. We write $S\Rr_L T$ for the same question after extension of scalars to $L$. No injectivity, surjectivity or inverse is required. The local maps in \eqref{eq:aug} are free to depend on the full data, including $C$.

There is an immediate way to obtain \eqref{eq:aug} from \eqref{eq:plain}. Take $M_i=A_i\ds I_{W_i}$. The converse is a statement about all solutions of the larger problem. It does not ask whether a \emph{particular} solution was constructed by adjoining identity maps.

\begin{thm}[Exact cancellation]\label{th:main}
For fixed $d\ge2$ and a field $k$, the implication
\[
 S\ds C\Rr T\ds C\quad\Longrightarrow\quad S\Rr T
\]
holds for every triple of tensors if and only if $k$ is infinite or $d=2$.
\end{thm}

In order two the comparison amounts to a rank inequality. In higher order the infinite-field proof eliminates a block from each map by a rational substitution. The parameters must satisfy one product equation. Over a small field there need not be enough invertible choices for the substitution. Failure of a particular substitution would say very little by itself. We construct triples for which \emph{all} systems of local maps in the smaller problem fail.

\begin{thm}[Failure degrees]\label{th:degrees}
Fix a prime power $q$ and an order $d\ge3$. For a triple over $\F_q$ satisfying \eqref{eq:aug} over $\F_q$, let
\[
 \mathcal D(S,T)=
 \{e\in\N_{>0}: S\not\longrightarrow_{\F_{q^e}} T\}.
\]
As the triple varies, these sets are exactly the finite subsets of $\N_{>0}$ closed under taking positive divisors.
\end{thm}

For example, one triple can fail over extensions of degrees $1,2,3,4,6,12$ and succeed at every other degree. Arbitrarily large gaps between the ground field and the first successful extension are possible. The same larger restriction, defined over the ground field, works at all degrees.

There is a separate question about \eqref{eq:aug} when it holds only approximately. Over $\C$ use Hilbert spaces, orthogonal direct sums and the Hilbert tensor norm. Put
\begin{equation}\label{eq:dist}
 \Dt(S,T)=\min_{\opn{A_i}\le1}
        \nr{(\ten_i A_i)S-T}.
\end{equation}
Write $\Di$ for the analogous minimum with $A_i^*A_i=I$. We use $\Di$ when $\dim U_i\le\dim V_i$ for all $i$. An isometry between spaces of equal dimension is unitary. The minimum in each definition exists by compactness. We use $\Db$ to denote either error, keeping the choice fixed throughout a comparison.

\begin{thm}[Sharp error factor]\label{th:metric}
Let $r$ be the smallest rank of the one-site flattenings of $C$. For either choice in \eqref{eq:dist} and its isometric version,
\[
 \frac{\Db(S,T)}{\sqrt{1+r}}
 \ \le\ \Db(S\ds C,T\ds C)
 \ \le\ \Db(S,T).
\]
For every $d\ge2$ and every $r\ge0$, equality in the first inequality is possible with positive error, nonzero scalar $S,T$ and unitary local maps on the enlarged spaces.
\end{thm}

Only one auxiliary factor has to have small effective dimension. In particular the lower bound does not use the tensor rank of $C$, which can be much larger than $r$. The errors are absolute, with the primary blocks kept at their original scale. Renormalizing the augmented tensors would change the question.

Here is the example showing sharpness. Place $0<a<b$ in coordinate zero and use the positive amplitudes
\[
 c_j=a+\frac{j}{r+1}(b-a),\qquad 1\le j\le r,
 \qquad C=\sum_{j=1}^r c_j e_j^{\ot d}.
\]
The primary error is $b-a$, by the triangle inequality and the identity maps. Apply the same cyclic shift $j\mapsto j+1\bmod(r+1)$ at all sites. There are $r+1$ orthogonal errors of equal size $(b-a)/(r+1)$. Their squared sum gives the claimed value, once the lower bound is known. For $r=0$ we take $C=0$.

This construction uses increasing auxiliary norm as the dimension grows. We will also determine the optimum under a norm budget. Write $s_1(C)$ for the rank of the flattening at the first site. For scalar data, limiting this single rank and allowing all other auxiliary sizes gives the same infimum as limiting every auxiliary dimension.

\begin{thm}[Two budgets]\label{th:budgets}
Let $0\le a<b$ and $E\ge0$. Minimize $\Db(a\ds C,b\ds C)$ over $C$ with $s_1(C)\le r$ and $\nr C\le E$. The square of the answer, for either error, is
\begin{equation}\label{eq:scalar}
 \min\left\{\sum_{j=0}^k (x_{j+1}-x_j)^2:
 \begin{array}{l}
 0\le k\le r,\quad \sum_{j=1}^k x_j^2\le E^2,\\
 a=x_0\le x_1\le\cdots\le x_{k+1}=b
 \end{array}\right\}.
\end{equation}
The minimum is realized by a diagonal auxiliary and a cycle. The same answer holds with $s_1$ replaced by the smallest one-site rank. At $a=0$, as $r\to\infty$, the optimal error tends to $\sqrt{b^2+E^2}-E$.
\end{thm}

The minimum in \eqref{eq:scalar} involves at most $r$ real variables, independently of the original number of factors. Section~\ref{sec:budget} reduces it further to a finite comparison of solutions of single monotone equations. In particular the equal increments in the sharpness example are forced by equality whenever the full improvement factor is attained.

\subsection{Structure of the arguments}

The first step is an identity, valid even when the augmented maps have a residual. At each site it replaces an arbitrary block map by a rational family of maps from $U_i$ to $V_i$. When the parameters have product one, the two contributions from the auxiliary tensor cancel exactly.

The field problem asks where one may evaluate this identity. We first prove positive results and describe the restrictions on the lower right blocks of a counterexample. We then build tensors over a finite field for which these restrictions on the blocks describe the actual obstruction, after taking sufficiently many copies of the blocks. The proof works in order three. In that case the naive number of possible maps would overwhelm the bound for a single map close to a scalar. We count those maps separately.

The analytic problem asks at which parameters the residual is small. We integrate over a torus with one product constraint. There are $d-1$ independent variables. The remaining dependent variable is handled by a one-site trace estimate. We give an intrinsic rank version, simultaneous variants and a truncation estimate. The final scalar optimization uses singular values and a constrained discrete Dirichlet problem.

\section{Relation to other comparisons}\label{sec:prior}

\subsection{Rank, subrank and cancellation}

The language of restriction and its compatibility with direct sum and tensor product are standard in algebraic complexity. See Strassen~\cite{Strassen}, Christandl, Vrana and Zuiddam~\cite{CVZ} and Christandl and Zuiddam~\cite{Surgery}. Let
\[
  \Delta_h=\sum_{j=1}^h e_j^{\ot d}.
\]
The tensor rank $R(X)$ is the least $h$ with $\Delta_h\Rr X$, and the subrank $Q(X)$ is the largest $h$ with $X\Rr\Delta_h$. Indeed the first comparison expands into a sum of $h$ simple tensors. The second asks to extract $h$ independent scalar multiplications. We use the conventions $\Delta_0=0$ and $R(0)=Q(0)=0$.

The additivity question for tensor rank asks whether
\[
 R(X\ds Y)=R(X)+R(Y).
\]
Shitov~\cite{Shitov} gave a counterexample. Low-dimensional and special positive results include those of Buczy\'nski, Postinghel and Rupniewski~\cite{BPR} and Rupniewski~\cite{Rup}. Subrank can be strictly superadditive, as shown by Derksen, Makam and Zuiddam~\cite{DMZ}. For further results on subrank, field extensions and gaps under direct sum see Chen and Ye~\cite{CY}.

One can see the difference between additivity and cancellation directly in the equations. Suppose $R(X\ds Y)\le h+R(Y)$. Then
\[
 \Delta_h\ds \Delta_{R(Y)}\Rr X\ds Y.
\]
The two tensors in the second positions need not be equivalent. To apply Theorem~\ref{th:main} with $C=Y$ we would need the comparison with \emph{source} $\Delta_h\ds Y$. Thus even over $\C$, exact cancellation does not imply additivity. A subrank comparison has a corresponding mismatch at the target.

The failure in Theorem~\ref{th:degrees} also cannot be detected by any real-valued additive invariant monotone under restriction. For such an invariant $f$ with $f(X)\ge f(Y)$ on restrictions $X\Rr Y$, the premise gives
\[
 f(S)+f(C)\ge f(T)+f(C).
\]
Hence $f(S)\ge f(T)$ even when the smaller comparison fails. This applies in particular to spectral points in the sense of~\cite{Strassen,CVZ}. The comparison in this paper is on a single copy and requires exact maps over the specified field.

\subsection{Equivalence and approximation}

For invertible maps, direct-sum uniqueness theorems for multilinear forms give another approach to cancellation in the settings in which they apply. The center of a multilinear form is one tool for such decompositions~\cite{HLYZ}. The maps used here can be rectangular and singular. In the finite-field counterexamples the source of the smaller comparison has larger local dimensions than the target.

Border rank involves limits of unrestricted maps. The loss of closedness of the locus of bounded rank is important for tensor approximation, as in de Silva and Lim~\cite{dSL}. For geometric approaches to tensors of bounded rank and their limits see also Buczy\'nski and Landsberg~\cite{BL}. Alter~\cite{Alter} gives a scalar border-rank nonadditivity construction over the real and complex fields. An example of the form
\[
 \underline R(X)=h+1,\qquad
 \underline R(X\ds \Delta_1)=h+1
\]
would already rule out unrestricted border cancellation with a scalar summand. Indeed the larger diagonal source can be written as $\Delta_h\ds\Delta_1$. We use no border-rank result in our arguments. In Theorem~\ref{th:metric} each local operator has norm at most one, a hypothesis used before taking any average.

\subsection{Two ways to return an auxiliary}

A separate comparison appends an auxiliary by tensor product at every site. Its local spaces are $U_i\ot W_i$ and $V_i\ot W_i$. There are no distinguished main and auxiliary columns of a local map of this type. In quantum information, Jonathan and Plenio~\cite{JP} introduced entanglement catalysis for transformations by local operations and classical communication. Multiple multipartite states and local transformations are studied by Neven, Gunn, Hebenstreit and Kraus~\cite{Neven}. Datta et al.~\cite{Datta} survey several models of catalysis. The approximate return of entanglement in the tensor-product model is central to the embezzling families of van Dam and Hayden~\cite{vDH}.

The author's earlier papers on exact catalytic rigidity~\cite{Rigid} and degenerations to products of shared labels~\cite{Shared} treat tensor-product auxiliaries. In particular the shared-label hypothesis there is a condition on a principal target. Here both principal tensors are arbitrary. The direct sum permits the output to be tested against graphs of linear maps $W_i\to V_i$. This feature is essential to the proof. None of the present theorems supplies general cancellation for the tensor-product operation. Even the scalar data of Theorem~\ref{th:budgets} distinguish the two operations, since a scalar tensor product just rescales the auxiliary.

\subsection{Tools and attribution}

The rational maps we use are transfer functions of block operators. In the analytic setting they are closely related to the contractive and isometric realizations used for Schur functions. See Debnath and Sarkar~\cite{DS} for the disk convention and Ball, Kurula, Staffans and Zwart~\cite{BK} for a treatment including the half-plane convention. Our use of the transfer formula couples one parameter per tensor factor. We derive the norm estimates needed here from finite-dimensional identities.

The finite-field proof involves an elementary fact about two linear maps and its quantitative use after taking quotients. For the general study of locally linearly dependent spaces of maps see de Seguins Pazzis~\cite{LLD1,LLD2}. We use the directional condition $Ax\in\Span(Bx)$ for every $x$, which also specifies the behavior on $\ker B$. Our metric optimization uses the classical singular-value inequality of Mirsky~\cite{Mirsky} and the variational theory of singular values~\cite{Bhatia}. Proofs for the precise inequalities used below are included.

\section{Elimination of the auxiliary blocks}\label{sec:transfer}

Fix maps as in \eqref{eq:aug}, without assuming that equation. In block form put
\begin{equation}\label{eq:block}
 M_i=\bmat{A_i}{B_i}{E_i}{F_i}.
\end{equation}
Thus $A_i:U_i\to V_i$, $B_i:W_i\to V_i$, $E_i:U_i\to W_i$ and $F_i:W_i\to W_i$. The upper left blocks need not solve \eqref{eq:plain}. Define the full residual
\[
 R=(\ten_i M_i)(S\ds C)-(T\ds C)
      \ \in\ \ten_i(V_i\ds W_i).
\]
This residual includes every mixed block. Approximating just the two pure blocks would give a different error test.

For any maps $L_i:W_i\to V_i$ define
\[
 P_i=[\,I\ \ L_i\,],\quad H_i=A_i+L_i E_i,
 \quad G_i=B_i+L_iF_i.
\]
The kernel of $P_i$ is the graph of $-L_i$ in the order $(V_i,W_i)$. Multiplication gives
\[
 P_iM_i=[\,H_i\ \ G_i\,].
\]
Apply $\ten_i P_i$ to the residual. By linearity on the two pure summands,
\begin{equation}\label{eq:raw}
 (\ten_i P_i)R
 =(\ten_i H_i)S-T+(\ten_i G_i)C-(\ten_i L_i)C .
\end{equation}
No dimension count is needed in this identity. The simple requirement
\begin{equation}\label{eq:matching}
        \ten_i G_i=\ten_i L_i
\end{equation}
removes the dependence of the right side on $C$.

\begin{lem}[Product condition]\label{lem:transfer}
Suppose $c_i\in k^\times$, $\prod_i c_i=1$, and each $c_iI-F_i$ is invertible. Then
\begin{align}
 L_i&=B_i(c_iI-F_i)^{-1},&
 H_i&=A_i+B_i(c_iI-F_i)^{-1}E_i\label{eq:transfer}
\end{align}
satisfy
\begin{equation}\label{eq:reduced}
       (\ten_i H_i)S-T=(\ten_i P_i)R.
\end{equation}
The same conclusion holds if any one $F_i$ is invertible, without the scalar hypotheses, for a possibly different choice of $L_i$.
\end{lem}
\begin{proof}
With \eqref{eq:transfer} we have $L_i(c_iI-F_i)=B_i$, hence $G_i=c_iL_i$. On taking the tensor product the scalars cancel. If $F_j$ is invertible, take $L_j=-B_jF_j^{-1}$ and $L_i=0$ elsewhere. Then $G_j=0$ and at least one $L_i$ is zero because $d\ge2$. Both sides of \eqref{eq:matching} vanish. In either case use \eqref{eq:raw}.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Latex,thick,every node/.style={font=\small}]
\node (u) at (0,2.2) {$U_i$};
\node (w) at (0,0) {$W_i$};
\node (v) at (5,2.2) {$V_i$};
\node (y) at (5,0) {$W_i$};
\node[draw=sea,rounded corners,fill=sea!6,inner sep=6pt] (o) at (8.4,1.1) {$V_i$};
\draw[->,ink] (u)-- node[above] {$A_i$}(v);
\draw[->,ink] (w)-- node[below] {$F_i$}(y);
\draw[->,clay] (u)-- node[pos=.12,below] {$E_i$}(y);
\draw[->,clay] (w)-- node[pos=.12,above] {$B_i$}(v);
\draw[->,sea] (v)-- node[above] {$I$}(o);
\draw[->,sea] (y)-- node[below] {$L_i$}(o);
\end{tikzpicture}
\caption{The two columns after applying $P_i$. From $U_i$ the sum over the paths is $H_i$. From $W_i$ it is $G_i=c_iL_i$. Only the product of the $c_i$ has to be one.}
\label{fig:paths}
\end{figure}

For the analysis we will use the coordinate $z_i=1/c_i$. In that coordinate the two matrix functions are
\begin{equation}\label{eq:z}
 \begin{split}
 L_i(z_i)&=z_i B_i(I-z_iF_i)^{-1},\\
 H_i(z_i)&=A_i+z_iB_i(I-z_iF_i)^{-1}E_i .
 \end{split}
\end{equation}
In algebraic applications we use either coordinate. The identity holds over the rational function field $k(z_1,\ldots,z_{d-1})$ after setting $z_d=(z_1\cdots z_{d-1})^{-1}$. Each parameter is transcendental over $k$ and $\det(I-zF_i)$ has constant coefficient one.

\subsection{A converse about the local formula}

The equations for $L_i$ are particularly transparent when $B_i$ is injective. This is the choice we will make in constructing examples over finite fields.

\begin{prop}\label{prop:formula}
Suppose each $W_i$ is nonzero, each $B_i$ is injective and every $F_i$ is singular. There are $L_i$ satisfying \eqref{eq:matching} if and only if there are regular parameters as in Lemma~\ref{lem:transfer}. Every solution of \eqref{eq:matching} has the form \eqref{eq:transfer}.
\end{prop}
\begin{proof}
Since $G_i$ agrees with $B_i$ on $\ker F_i$, it is nonzero. Thus the left side of \eqref{eq:matching} is nonzero and all $L_i$ are nonzero. Under the natural identification of the tensor product of map spaces with the space of maps between tensor products, we have equality of two nonzero simple tensors. Their corresponding factors are proportional. Indeed, contracting all other factors by suitable linear functionals gives the same one-dimensional image at each chosen site. Write $G_i=c_iL_i$. Equality of the products gives $\prod_i c_i=1$. Now $L_i(c_iI-F_i)=B_i$. The right side has trivial kernel, so the square factor $c_iI-F_i$ is invertible. The other direction is Lemma~\ref{lem:transfer}.
\end{proof}

The proposition concerns equality of two \emph{maps on the entire auxiliary tensor space}. A solution on one given $C$ may well exist when the two maps are different. Even the failure of \eqref{eq:raw} to eliminate a particular $C$ would leave open the possibility of finding unrelated maps from $S$ to $T$. Both issues have to be addressed to prove necessity in Theorem~\ref{th:main}.

\section{Exact cancellation and descent}\label{sec:exact}

\subsection{Choosing the parameters}

For each endomorphism $F_i$ put
\[
 Z_i=\{c\in k^\times:\det(cI-F_i)=0\},\qquad b_i=\abs{Z_i}.
\]
We have $b_i\le \dim W_i$, with a strict inequality if $F_i$ is singular. Only distinct roots in the field count. A zero-dimensional space contributes no forbidden parameters and its endomorphism is invertible.

\begin{prop}[Regular choices]\label{prop:regular}
If $k$ is infinite there is a product-one tuple with $c_i\notin Z_i$ for every $i$. Over a finite field this holds whenever
\begin{equation}\label{eq:sum}
 \sum_i b_i<\abs{k^\times}.
\end{equation}
A second sufficient condition is that $b_i<\abs{k^\times}$ for all $i$ and $b_j+b_\ell<\abs{k^\times}$ for some two distinct sites.
\end{prop}
\begin{proof}
Under the second condition choose allowed parameters at all sites except $j,\ell$. The required product $c_j c_\ell$ is some $a\ne0$. Choose $c_j$ outside $Z_j\cup a Z_\ell^{-1}$. Then $c_\ell=a/c_j$ works. The same proof works over an infinite field since all the excluded sets are finite. The sum condition implies the second condition. Alternatively, for \eqref{eq:sum} choose $d-1$ independent uniform nonzero parameters and set the last by the product rule. Every parameter is individually uniform. The probability of any forbidden choice is at most $\sum_i b_i/\abs{k^\times}$.
\end{proof}

\begin{cor}\label{cor:positive}
Over any infinite field \eqref{eq:aug} implies \eqref{eq:plain}. Over $\F_q$ the implication holds whenever a given witness satisfies either sufficient condition of Proposition~\ref{prop:regular}, or has one invertible $F_i$. Over an extension of more than $1+\sum_i\dim W_i$ elements it always holds.
\end{cor}
\begin{proof}
Use Lemma~\ref{lem:transfer} with $R=0$. For the extension assertion one must bound the number of roots over the new field. The dimension bound holds over every extension.
\end{proof}

For $d=2$, choose bases and represent a tensor by a matrix $X$. The local action is $X\mapsto A_1XA_2^{\mathsf T}$. A target $Y$ is obtainable exactly when $\rk Y\le\rk X$. Necessity follows from rank monotonicity. For sufficiency, row and column operations take both matrices to rectangular identity blocks with padding by zeros. A projection to the smaller block, followed by the appropriate coordinate inclusions and inverse operations, gives the maps. Since matrix rank adds under direct sum, cancellation holds over every field. Together with Corollary~\ref{cor:positive}, this proves the positive direction of Theorem~\ref{th:main}.

\subsection{Removing unused auxiliary directions}

For a tensor $C\in\ten_i W_i$, let $\mathcal W_i(C)$ be the image in $W_i$ of contraction by the duals of all the other factors. Put $s_i(C)=\dim\mathcal W_i(C)$. This is the rank of the mode-$i$ flattening, defined independently of any scalar product. Choose a complementary subspace at each site. In the corresponding bases, all coefficients involving even one complementary basis vector are zero. Thus $C\in\ten_i\mathcal W_i(C)$.

If we start with \eqref{eq:aug}, restrict each auxiliary input to $\mathcal W_i(C)$ and project each auxiliary output onto the same subspace. This leaves both the input and the specified output unchanged, in their reduced formats. Conversely a solution on these spaces extends by zero on unused input directions. Hence all the dimension conditions for exact cancellation can use the $s_i(C)$. Over extension fields the ranks are unchanged because they are detected by minors.

\begin{cor}\label{cor:size}
Suppose cancellation fails over $\F_q$. After reducing to the supports of $C$ we necessarily have
\[
 q-1\le \sum_i (s_i(C)-1).
\]
More precisely, for any solution in the reduced spaces all the $F_i$ are singular. Either some $F_i$ has all of $\F_q^\times$ as eigenvalues or every pair of distinct sites satisfies
\[
 s_j(C)+s_\ell(C)\ge q+1.
\]
\end{cor}
\begin{proof}
When all $F_i$ are singular, $b_i\le s_i(C)-1$. Apply the two tests of Proposition~\ref{prop:regular} and use Lemma~\ref{lem:transfer}.
\end{proof}

For example, a single nonzero simple tensor can always be cancelled. More generally any direct sum of simple tensors on disjoint blocks can be cancelled, one at a time, without a field-size hypothesis. This observation prevents the standard diagonal tensor of any size from serving as a counterexample.

\begin{cor}[Diagonal comparisons]\label{cor:diag}
Over every field, for every $s\ge0$,
\[
 R(X\ds\Delta_s)=R(X)+s,\qquad
 Q(X\ds\Delta_s)=Q(X)+s.
\]
\end{cor}
\begin{proof}
First suppose an auxiliary has one-dimensional supports. If one lower right block is invertible Lemma~\ref{lem:transfer} applies. Otherwise all are zero and $c_i=1$ works. Associate a diagonal tensor as a succession of one-dimensional summands and cancel from the last to the first. The identification of grouped direct sums is a local isomorphism. Zero padding may be removed at any step.

Write $h=R(X\ds\Delta_s)$. Projection gives $h\ge s$ because the diagonal has a flattening of rank $s$. The restriction
$\Delta_{h-s}\ds\Delta_s\Rr X\ds\Delta_s$
gives $\Delta_{h-s}\Rr X$ by cancellation. The reverse bound follows by direct sum. For subrank, $h=Q(X\ds\Delta_s)$ is at least $Q(X)+s$ by direct sum. Cancelling in the restriction to $\Delta_{h-s}\ds\Delta_s$ gives $h-s\le Q(X)$.
\end{proof}

The rank identity also follows from standard substitution arguments in the direct-sum literature~\cite{BPR}. The proof here explains why the two identities can be obtained with the same local elimination.

\subsection{Common maps on families}

Let $\{S_\alpha,T_\alpha,C_\alpha\}_{\alpha\in I}$ be a family in the same three formats, with no finiteness condition on its index set. Suppose the same $M_i$ solve all the augmented equations. Whenever the hypotheses of Lemma~\ref{lem:transfer} hold, the same $H_i$ solve all the smaller equations. This follows from \eqref{eq:reduced}, since the choice of $L_i$ depends only on the $M_i$. In particular, infinitely many forbidden directions do not arise from an infinite index set. Over $k$ infinite one may also apply this to polynomial families over $k$ with a single tuple of maps, as an identity of coefficients.

This simultaneous statement has a different order of quantifiers from the assertion that for each individual tensor some restriction exists. In the metric version below we will ask for the same maps to control a sum of squared errors. In that setting one must choose the parameters \emph{after} forming the aggregate error.

\subsection{What extensions can do}

Let $q$ be fixed and suppose \eqref{eq:aug} holds over $\F_q$. Finiteness of $\mathcal D(S,T)$ follows from Corollary~\ref{cor:positive}. If $f\mid e$, the field of $q^f$ elements embeds over $\F_q$ into the field of $q^e$ elements~\cite{LN}. Any restriction over the smaller field then works over the larger. Thus $e\in\mathcal D(S,T)$ implies $f\in\mathcal D(S,T)$. This proves necessity in Theorem~\ref{th:degrees}. It gives the numerical constraint
\begin{equation}\label{eq:necessary}
   e\in\mathcal D(S,T)\quad\Longrightarrow\quad
   q^e-1\le\sum_i(s_i(C)-1).
\end{equation}
A random choice of parameters is useful only for the upper bound on the possible failure degrees. To realize those degrees we need control of arbitrary maps, for which we turn to linear algebra over finite extensions.

\subsection{A boundary that survives arbitrary return}

The comparison over an infinite extension can give a sharp answer over a finite field if both the obstruction and the constructions are insensitive to extension. Here is an example in order four. Over a field $k$ of characteristic different from two define
\begin{align*}
 Z_h&=\sum_{x,y\in\F_2^h}(-1)^{x\cdot y}
       e_x\ot e_x\ot e_y\ot e_y,\\
 X_{p,t}&=\sum_{i=1}^p\sum_{j=1}^t e_i\ot e_i\ot e_j\ot e_j.
\end{align*}
The binary vectors are just labels. All maps and coefficients are over $k$. The target is a product of one pair at the first two sites and one at the last two sites.

\begin{cor}\label{cor:sign}
Let $h,p,t\ge1$, $N=2^h$, and let $C$ be any fourth-order tensor over $k$. If $Z_h\ds C\Rr X_{p,t}\ds C$, then $p+t\le N+1$. At equality the attainable splits are precisely those with $\min(p,t)\le2$. For $h=3$ the largest product $pt$ is $16$.
\end{cor}
\begin{proof}
Extend an augmented comparison to $k(z)$ for an indeterminate $z$. This field is infinite, so Corollary~\ref{cor:positive} removes $C$. Theorem 1.1 of~\cite{Sign} over $k(z)$ gives the sum bound and the necessary boundary condition. Its constructions over $k$ supply the attainable boundary splits, to which we adjoin the identity on $C$.

For $h=3$ the sum is at most nine. At nine the permitted splits give products at most fourteen. At sum at most eight the product is at most sixteen. The integral construction for $(4,4)$ in~\cite[Section 6]{Sign} works over $k$ and again extends by the identity.
\end{proof}

For the rational three-copy optimum without an auxiliary, see also Gehring~\cite[Theorem 1]{Gehring}, which credits the earlier solution by M.~Collier and gives a separate proof. Corollary~\ref{cor:sign} concerns return by direct sum, a different operation from adjoining shared tensor factors. The argument makes no general assertion that a restriction found over $k(z)$ descends to $k$. The special comparison has explicit ground-field witnesses for the attainable cases in the statement.

\section{Rank estimates for families of local maps}\label{sec:rank}

We isolate the linear algebra underlying both counting arguments. In this section the field $K$ is arbitrary. If $A,B:X\to Y$ are maps of finite-dimensional $K$-spaces, define
\[
 \delta(A,B)=\min_{c\in K}\rk(A-cB).
\]
The minimum exists because the set of ranks is a nonempty finite set of integers. The order of the arguments matters. For example $\delta(0,B)=0$ and $\delta(B,0)=\rk B$.

\begin{lem}[Directional dependence]\label{lem:depend}
Suppose $Ax\in\Span(Bx)$ for every $x\in X$. Then $A=cB$ for some $c\in K$.
\end{lem}
\begin{proof}
The hypothesis gives $A=0$ on $\ker B$, so $A$ induces a linear map $D: \im B\to Y$. Every vector in $\im B$ maps to its own span. In a basis of $\im B$ the map is diagonal, with its image in $\im B$. Evaluating at the sum of any two distinct basis vectors gives equality of the corresponding diagonal entries. For dimension at most one the conclusion holds directly.
\end{proof}

Here $\Span(0)=0$. Omitting this condition at the zero vector of the image would make the inference false for two independent functionals taking values in a common line.

\begin{lem}[Separating a subspace]\label{lem:sep}
For each pair $A,B$ there exist a subspace $X'\subseteq X$ and a quotient map $p:Y\to Y'$ such that
\[
 \dim X'\ge\frac{\delta(A,B)}{3},\qquad
 pB|_{X'}=0,\qquad pA|_{X'}\ \text{is injective}.
\]
In fact one may choose $Y'=Y/B(X')$.
\end{lem}
\begin{proof}
If $\delta(A,B)=0$ take $X'=0$. Otherwise choose a maximal list $x_1,\ldots,x_h$ for which all $2h$ vectors $Ax_j,Bx_j$ are linearly independent. Let $D$ be their span and let $\rho:Y\to Y/D$. If $3h\ge\delta(A,B)$ the span of the $x_j$ works, since the independence gives $A(X')\cap B(X')=0$ and $\dim A(X')=h$.

Assume $3h<\delta(A,B)$. If $h=0$, Lemma~\ref{lem:depend} gives an $x$ with $Ax\notin\Span(Bx)$. To know whether this one vector suffices we still need an upper bound on $\delta$. We obtain one for all $h$ by distinguishing two cases.

\smallskip
\emph{First case.} If $\rho B=0$, then $\rk B\le2h$. The rank of $A$ modulo $\im B$ is at least
\[
 \rk A-\rk B\ge\delta(A,B)-2h>\delta(A,B)/3 .
\]
Choose vectors whose images under $A$ are independent modulo $\im B$ and span the projected image. Their span works, since quotienting by just $B(X')$ retains independence.

\smallskip
\emph{Second case.} Suppose $\rho B\ne0$. For each $x$ the two vectors $\rho Ax$ and $\rho Bx$ are dependent, since otherwise we could enlarge the list. If $\rho Ax\in\Span(\rho Bx)$ for all $x$, Lemma~\ref{lem:depend} would yield $\delta(A,B)\le2h$. Thus there is $x$ with $\rho Bx=0$ and $\rho Ax\ne0$. For every $y$ with $\rho By\ne0$, dependence at $y$ and at $x+y$ forces $\rho By$ into the line $K\rho Ax$. It also puts $\rho Ay$ on this line. Vectors with $\rho By=0$ are differences of two vectors with nonzero $\rho B$-images, so the entire image of $\rho A$ lies on the line. We conclude that
\[
 3h<\delta(A,B)\le\rk A\le2h+1.
\]
This forces $h=0$ and $\delta(A,B)=1$. The vector $x$ above now satisfies $Bx=0$, $Ax\ne0$, so $X'=Kx$ works.
\end{proof}

The use of a maximal list of \emph{pairs} ensures that the projection killing all the selected $B$-images leaves the selected $A$-images independent. A greedy choice of just one new independent $A$-image at each step need not preserve that property when a later $B$-image is added.

\begin{cor}[Tensor rank of a difference of maps]\label{cor:rank}
For $A_i,B_i:X_i\to Y_i$ and any index $j$,
\begin{equation}\label{eq:lower}
 \rk\left(\ten_i A_i-\ten_i B_i\right)
 \ge \frac{\delta(A_j,B_j)}{3}
           \prod_{i\ne j}\rk A_i .
\end{equation}
Here the rank on the left is ordinary matrix rank of the map between the two tensor products.
\end{cor}
\begin{proof}
Apply Lemma~\ref{lem:sep} to the $j$th pair. Restrict that input factor to $X'$ and take the indicated quotient on the output. This kills the second product. The image of a tensor product of linear maps is the tensor product of their images, so the rank of the surviving map is the product of the ranks. Neither restriction nor projection increases rank.
\end{proof}

\subsection{A displacement estimate}

For endomorphisms $L_i$ of $K^N$, write
\[
 \Delta(L)=I-\ten_i L_i,\qquad
 \eta_i=\min_{c\in K}\rk(L_i-cI).
\]
Applying Corollary~\ref{cor:rank} to $A_i=I$, $B_i=L_i$ gives
\begin{equation}\label{eq:displace}
 \rk\Delta(L)\ge \tfrac13 N^{d-1}\max_i\eta_i .
\end{equation}
Indeed for $c\ne0$ the rank of $I-cL_i$ is at least $\eta_i$, and the same holds for $c=0$. There is a sharper bound when at least one $L_i$ is nonscalar. Choose a vector $v$ with $v\notin\Span(L_i v)$, using Lemma~\ref{lem:depend} and the nonscalar assumption. Restrict that site to $Kv$ and project out $K L_i v$. The first product survives injectively, giving
\begin{equation}\label{eq:one}
        \rk\Delta(L)\ge N^{d-1}.
\end{equation}
When all $L_i$ are scalar, either their scalars have product one or $\rk\Delta(L)=N^d$. Thus \eqref{eq:one} holds whenever $\Delta(L)\ne0$, and $\Delta(L)=0$ exactly for the scalar tuples with product one.

For a finite field $K$ of size $Q$, there are at most
\begin{equation}\label{eq:count}
        Q^{\,d(1+2Nh)}
\end{equation}
tuples with every $\eta_i\le h$. Indeed any $N$ by $N$ matrix of rank at most $h$ can be written as a product of matrices of sizes $N$ by $h$ and $h$ by $N$. Choose these factors and the scalar for each $i$. Counting each possible representation produces an upper bound. In particular the logarithm to base $Q$ of \eqref{eq:count} is linear in $N$ at fixed $h,d$.

\section{An obstruction in the auxiliary space}\label{sec:aux}

Let $K$ be a field and take nonzero finite-dimensional spaces $W_i$ with endomorphisms $F_i$. We use the following two conditions on those endomorphisms.
\begin{enumerate}
\item[(i)] Each $F_i$ is singular.
\item[(ii)] There are no $c_i\in K^\times$ of product one with $c_iI-F_i$ invertible for every $i$.
\end{enumerate}
For fixed $F_i$ these are the only possibilities left after Lemma~\ref{lem:transfer}. We first give a rank estimate when the singularities have large multiplicity. The multiplicity we use is the dimension of the kernel, rather than that of a generalized eigenspace.

\begin{lem}\label{lem:rankaux}
Assume (i) and (ii). Suppose every eigenvalue of every $F_i$ that belongs to $K$, including zero, has eigenspace of dimension at least $m$, where $m\ge1$. For arbitrary $K_i\in\End(W_i)$ set $A_i=I+K_iF_i$. Then
\begin{equation}\label{eq:auxrank}
 \rk\left(\ten_i A_i-\ten_i K_i\right)\ge \gamma_d m^d,\qquad
 \gamma_d=\min\{1/12,2^{-d}\}.
\end{equation}
\end{lem}
\begin{proof}
On $\ker F_i$ the map $A_i$ agrees with the identity, so $\rk A_i\ge m$. If $\delta(A_j,K_j)\ge m/4$ for some $j$, apply \eqref{eq:lower}. Otherwise for each $i$ choose a scalar $c_i$ such that
\[
 D_i=A_i-c_iK_i=I-K_i(c_iI-F_i),\qquad \rk D_i<m/4.
\]
On $\ker(c_iI-F_i)$ the map $D_i$ is the identity. Our multiplicity assumption shows that this kernel is zero. In particular $c_i\ne0$, and condition (ii) forces $\prod_i c_i\ne1$.

The equation for $D_i$ gives $\rk K_i\ge \dim W_i-\rk D_i$, since $\rk(I-D_i)\ge\dim W_i-\rk D_i$. Put $U_i'=\ker D_i$. Then
\begin{equation}\label{eq:reskr}
 \rk(K_i|_{U_i'})\ge\dim W_i-2\rk D_i>m/2.
\end{equation}
On the product of the $U_i'$ the difference in \eqref{eq:auxrank} is $(\prod_i c_i-1)\ten_i K_i|_{U_i'}$. By \eqref{eq:reskr} the rank is greater than $(m/2)^d$, as required.
\end{proof}

In our realization of all failure degrees, each $F_i$ has \emph{every} element of $K$ as an eigenvalue. Then every $A_i-cK_i$ has rank at least $m$ because it is the identity on $\ker(cI-F_i)$. This gives \eqref{eq:auxrank} directly with $1/3$ in place of $\gamma_d$. The more general estimate permits different sets of forbidden parameters at different sites.

\subsection{One tensor avoiding many equations}

For the counting arguments, fix $k=\F_q$ and write $k_e=\F_{q^e}$ in an algebraic closure of $k$. Extension of a map or vector from $k$ to $k_e$ is implicit. An important feature of the construction is that we may avoid equations over several different $k_e$ using vectors chosen over $k$.

\begin{lem}[Base-field counting]\label{lem:pivot}
Let $x$ be uniform in $k^M$ and let $H$ be a matrix with $M$ columns and entries in an extension $K$ of $k$. For any fixed right side $y$ over $K$,
\[
       \Pr[Hx=y]\le q^{-\rk_K H}.
\]
\end{lem}
\begin{proof}
Choose $\rk_K H$ independent columns. Condition on all coordinates of $x$ except those indexed by the chosen columns. There is at most one choice of the remaining coordinates even over $K$. The conditional probability is therefore at most the stated value. Average over the coordinates that were fixed.
\end{proof}

We use $q$ in this exponent even if the equations are over $k_e$. The number of candidate maps, in contrast, must be counted over the whole field $k_e$.

\begin{prop}\label{prop:avoid}
Fix $d\ge3$, and nonzero spaces $W_i^0$ over $k$ with endomorphisms $F_i^0$. Let $J$ be a nonempty finite set of positive integers such that (i) and (ii) hold for $F_i^0$ over $k_e$ for each $e\in J$. For a positive integer $m$ write
\[
 W_i=(W_i^0)^{\ds m},\qquad F_i=(F_i^0)^{\ds m},\qquad n_i=\dim W_i.
\]
For all sufficiently large $m$ there exists $C\in\ten_i W_i$ over $k$ such that for every $e\in J$ and every tuple of endomorphisms $K_i$ of $(W_i)_{k_e}$ we have
\begin{equation}\label{eq:avoid}
       (\ten_i K_i)C\ne \left(\ten_i(I+K_iF_i)\right)C.
\end{equation}
A sufficient numerical condition is
\begin{equation}\label{eq:mcondition}
   \abs J\, q^{\,h\sum_i n_i^2-\gamma_d m^d}<1,
   \qquad h=\max J .
\end{equation}
\end{prop}
\begin{proof}
Repeating the blocks leaves the set of eigenvalues unchanged, and multiplies all eigenspace dimensions by $m$. For each $e$ and each tuple of maps, Lemmas~\ref{lem:rankaux} and~\ref{lem:pivot} show that equality in \eqref{eq:avoid} has probability at most $q^{-\gamma_d m^d}$ for a uniform $C$ over $k$. The number of tuples over $k_e$ is $q^{e\sum_i n_i^2}$. A union bound proves the assertion. In \eqref{eq:mcondition} the positive term in the exponent is quadratic in $m$ and the negative term has degree $d\ge3$.
\end{proof}

It is the endomorphisms that are repeated here. The tensor $C$ is chosen in the \emph{whole} tensor product of the larger spaces. A direct sum of repeated tensors could admit extra maps that vanish on most of the mixed blocks. The freedom to choose all coefficients of $C$ supplies the exponent $m^d$.

\begin{ex}[A small set of forbidden scalars]
Over $\F_2$ take $F_i^0=\diag(0,1)$ at each of three sites. There is only one nonzero scalar and it is forbidden at every site. With $J=\{1\}$ the improved $1/3$ constant gives a probability at most
\[
          2^{12m^2-m^3/3}
\]
for any violation of \eqref{eq:avoid}. Thus $m=37$ suffices. This dimension estimate is only a convenient sufficient size. It does not address the smallest possible example over $\F_2$.
\end{ex}

\section{Forcing the maps on the principal block}\label{sec:force}

Given $C$ as above, we will encode the failed equalities \eqref{eq:avoid} in a single comparison $S\Rr T$. All local maps in that comparison are arbitrary. We arrange that any solution would have to act on a distinguished family of subspaces by scalar maps with product one.

\subsection{A counting lemma with a translated right side}

Continue to fix $d\ge3$, $J$, $k$ and $h=\max J$. Let $n_i$ be fixed nonnegative integers and put $n_\Sigma=\sum_i n_i$. For each $N$ let $V_i=k^N$. Over $k_e$ consider tuples
\[
 L_i:(V_i)_{k_e}\to(V_i)_{k_e},\qquad
 K_i:k_e^{n_i}\to(V_i)_{k_e}.
\]
For each such tuple specify an arbitrary tensor $Y_e(L,K)$ over $k_e$ in the target format $N,\ldots,N$. The rule may depend on $N$ but is fixed before choosing $T$.

\begin{lem}\label{lem:force}
For all sufficiently large $N$, there exists a tensor $T\in\ten_i V_i$ over $k$ for which every solution, over any $k_e$ with $e\in J$, of
\begin{equation}\label{eq:force}
       (I-\ten_i L_i)T=Y_e(L,K)
\end{equation}
has $L_i=\lambda_i I$ with $\prod_i\lambda_i=1$.
\end{lem}
\begin{proof}
Choose $T$ uniformly over $k$ and put $H=6hd$. We bound the probability of a solution with $\Delta(L)\ne0$ by distinguishing tuples for which some $\eta_i$ is large from those close to scalar maps. The numbers $\eta_i$ are computed over $k_e$.

If $\max_i\eta_i>H$, then by \eqref{eq:displace},
\[
       \rk\Delta(L)>(H/3)N^{d-1}.
\]
Even the count of all tuples $(L,K)$ at a fixed degree is at most $q^{h(dN^2+Nn_\Sigma)}$. The union bound and Lemma~\ref{lem:pivot} show that the probability of any such solution is at most
\begin{equation}\label{eq:large}
 \abs J\,q^{\,h(dN^2+Nn_\Sigma)-(H/3)N^{d-1}}.
\end{equation}
This tends to zero. Indeed $d-1\ge2$ and $H/3=2hd$.

If every $\eta_i\le H$, the count in \eqref{eq:count} applies, and the $K_i$ contribute at most $q^{hNn_\Sigma}$ further choices. As long as $\Delta(L)\ne0$, equation~\eqref{eq:one} yields the probability bound
\begin{equation}\label{eq:small}
 \abs J\,q^{\,h(d(1+2NH)+Nn_\Sigma)-N^{d-1}} .
\end{equation}
This too tends to zero because the positive term in the exponent is linear in $N$. For $N$ large enough the sum of \eqref{eq:large} and \eqref{eq:small} is less than one. The assertion follows from the characterization of $\Delta(L)=0$ after \eqref{eq:one}.
\end{proof}

The dimension $N$ is chosen after the $n_i$. No uniform bound on the size or complexity of the rule $Y_e$ is needed. The lemma makes no assumption that any solution to \eqref{eq:force} exists. Its purpose is to eliminate all but one type of putative solution.

\subsection{A restriction with prescribed lower right blocks}

Let $N\ge\max_i n_i$ and choose injections $B_i:W_i\to V_i$ over $k$. Write
\[
 U_i=V_i\ds W_i,\qquad J_i=\col{B_i}{F_i}:W_i\to U_i .
\]
For a tensor $T$ to be chosen, set
\begin{equation}\label{eq:construct}
 S=(T\ds C)-(\ten_i J_i)C\ \in\ \ten_i U_i .
\end{equation}
The tensor $S$ is allowed to have mixed blocks. Its $W_i$ coordinates are internal to the principal input and are separate from those of the returned summand.

\begin{lem}\label{lem:explicit}
For every $T$ and $C$, the tensor in \eqref{eq:construct} satisfies $S\ds C\Rr T\ds C$. The lower right blocks of the maps are precisely $F_i$.
\end{lem}
\begin{proof}
Use the following map at site $i$:
\[
 \begin{aligned}
 M_i:(V_i\ds W_i)\ds W_i &\longrightarrow V_i\ds W_i,\\
 ((v,w),u)&\longmapsto (v+B_i u,w+F_i u).
 \end{aligned}
\]
On the first input block the map is the identity of $U_i=V_i\ds W_i$, with the displayed output decomposition. On the second block it is $J_i$. The image of $S\ds C$ is therefore $S+(\ten_i J_i)C=T\ds C$. In these decompositions the block matrix is
\[
              \begin{bmatrix} I&0&B_i\\0&I&F_i \end{bmatrix}.
\]
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Latex,thick,every node/.style={font=\small}]
\draw[rounded corners,ink] (-.4,-.3) rectangle (2.1,2.5);
\draw[rounded corners,sea] (-.4,-2) rectangle (2.1,-.9);
\draw[rounded corners,ink] (6.8,-.3) rectangle (9.3,2.5);
\node (s1) at (.85,1.95) {$V_i$};
\node (s2) at (.85,.3) {$W_i$ inside $S$};
\node (s3) at (.85,-1.45) {$W_i$ in $C$};
\node (t1) at (8.05,1.95) {$V_i$};
\node (t2) at (8.05,.3) {$W_i$};
\draw[->,ink] (s1.east)--node[above] {$I$}(t1.west);
\draw[->,ink] (s2.east)--node[above,pos=.24] {$I$}(t2.west);
\draw[->,sea] (s3.east)--node[above,pos=.69] {$B_i$}(t1.west);
\draw[->,sea] (s3.east)--node[below] {$F_i$}(t2.west);
\end{tikzpicture}
\caption{The augmented map in Lemma~\ref{lem:explicit}. The two copies of $W_i$ have different roles. Only the bottom one disappears when we ask for a map from $S$ to $T$.}
\end{figure}

\begin{prop}\label{prop:hard}
If $C$ satisfies \eqref{eq:avoid}, then for sufficiently large $N$ there is a choice of $T$ over $k$ such that \eqref{eq:construct} admits no restriction $S\Rr_{k_e}T$ at any $e\in J$.
\end{prop}
\begin{proof}
Any possible local map for the smaller comparison has the form $[\,L_i\ \ K_i\,]:V_i\ds W_i\to V_i$. Applying these maps to \eqref{eq:construct} and equating the result to $T$ gives \eqref{eq:force} with
\begin{equation}\label{eq:rhs}
 Y_e(L,K)=(\ten_i K_i)C-
       \left(\ten_i(L_iB_i+K_iF_i)\right)C.
\end{equation}
This rule is independent of $T$, even though $S$ itself depends on $T$. Choose $T$ by Lemma~\ref{lem:force}. Then any solution has $L_i=\lambda_i I$ with $\prod_i\lambda_i=1$. In particular $Y_e(L,K)=0$.

Fix left inverses $D_i:V_i\to W_i$ of the injections $B_i$. Apply $\ten_i D_i$ to \eqref{eq:rhs} and put $\widehat K_i=\lambda_i^{-1}D_i K_i$. The first term becomes $(\ten_i\widehat K_i)C$, since the product of the $\lambda_i$ is one. The same cancellation of scalar factors in the second term leaves
\[
        \left(\ten_i(I+\widehat K_i F_i)\right)C .
\]
Equality contradicts \eqref{eq:avoid}. This argument accounts for every possible local map on the whole input of the smaller comparison.
\end{proof}

\subsection{Exactly when the block data suffice}

We can summarize the construction without reference to the dimensions $m,N$ used in its proof. For any linear maps $F_i^0$ on nonzero spaces over $k$, call an extension \emph{regular for the tuple} if at least one $F_i^0$ is invertible, or if there is a product-one tuple of nonzero scalars in the extension avoiding the respective eigenvalues. Regularity is invariant under taking nonempty repeated direct sums of the individual endomorphisms.

\begin{thm}[Realization of block obstructions]\label{th:block}
Fix $d\ge3$ and endomorphisms $F_i^0$ as above over $k=\F_q$. There exist $m\ge1$, tensors $S,T,C$ over $k$ and a witness to $S\ds C\Rr T\ds C$ with lower right blocks $(F_i^0)^{\ds m}$ such that for every field extension $L/k$,
\[
       S\Rr_L T
       \quad\Longleftrightarrow\quad
       L\text{ is regular for the tuple}.
\]
\end{thm}
\begin{proof}
Every infinite extension is regular, as is every sufficiently large finite extension by Proposition~\ref{prop:regular} applied to the original dimensions. Thus the nonregular finite extensions have degrees in a finite set $J$. If $J$ is empty take $m=1$, $C=0$, $T=0$ and use \eqref{eq:construct}. The spaces of the zero tensors may have the indicated dimensions.

Otherwise apply Proposition~\ref{prop:avoid} to this $J$. Then apply Lemma~\ref{lem:explicit} and Proposition~\ref{prop:hard}. At every regular extension Lemma~\ref{lem:transfer} gives the smaller restriction because repeating the blocks did not change regularity. The nonregular extensions have no such restriction by Proposition~\ref{prop:hard}. We use here that a finite extension of $\F_q$ is determined up to $\F_q$-isomorphism by its degree.
\end{proof}

This theorem is existential in the tensor entries. It does not claim that the lower right blocks of any given witness test whether cancellation is possible. For example, zero tensors admit all block data, regardless of regularity. The point is that a sufficient condition involving just those blocks becomes sharp for suitable tensors when block repetition is allowed.

\section{The sets of failure degrees}\label{sec:failure}

We now prescribe the spectra of the repeated maps so as to control all finite extensions at once. We recall the relevant finite-field facts to specify the field over which each step takes place. The standard finite-field structure results used here may be found in~\cite{LN}.

\subsection{Scalars of full degree}

An element of $k_e$ has \emph{degree} $f$ if $\F_q(\alpha)$ has dimension $f$ over $\F_q$. In particular $f$ divides $e$. A generator of the multiplicative group is of degree $e$. We need a small strengthening because of the product condition on the parameters.

\begin{lem}\label{lem:full}
For any $d\ge2$ and $e\ge1$ there are $c_1,\ldots,c_d\in k_e^\times$ of product one, each of degree $e$ over $\F_q$.
\end{lem}
\begin{proof}
Take a generator $\alpha$ of the cyclic group $k_e^\times$. We may use pairs $\alpha,\alpha^{-1}$. If $d$ is odd use in addition one triple $\alpha,\alpha,\alpha^{-2}$. For $e=1$ all these elements have degree one. If $e\ge2$ and $\alpha^{-2}$ were in a proper subfield containing $\F_q$, then its order would be at most $q^{e/2}-1$. But
\[
 \operatorname{ord}(\alpha^{-2})=
 \frac{q^e-1}{\gcd(2,q^e-1)}
 \ge\frac{q^e-1}{2}>q^{e/2}-1.
\]
The last strict inequality is $(q^{e/2}-1)^2>0$.
\end{proof}

\subsection{Construction for a given set}

Let $J$ be a finite, nonempty, divisor-closed set of positive integers. Then $1\in J$. In the polynomial ring $\F_q[t]$ take the finite collection $\mathcal P_J$ of all monic irreducible polynomials whose degrees belong to $J$. On
\[
 W^0=\bigoplus_{p\in\mathcal P_J}\F_q[t]/(p)
\]
let $F^0$ be multiplication by the residue of $t$ in each summand. This endomorphism is defined over the base field. Its matrix in the power bases is a direct sum of companion matrices. In particular it is singular because $p(t)=t$ occurs. Its characteristic polynomial is $\prod_{p\in\mathcal P_J}p(t)$.

\begin{lem}\label{lem:degrees}
The tuple with $F_i^0=F^0$ at every site is regular over $k_e$ if and only if $e\notin J$.
\end{lem}
\begin{proof}
If $e\in J$ then for each $\alpha\in k_e$ the degree of its minimal polynomial divides $e$, so that polynomial belongs to $\mathcal P_J$. Every element is therefore an eigenvalue. Conversely if $e\notin J$, every scalar of full degree in $k_e$ avoids the spectrum, and Lemma~\ref{lem:full} supplies a product-one tuple.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:degrees}]
Necessity was proved in Section~\ref{sec:exact}. For sufficiency, if $J$ is empty use $S=T$. Otherwise apply Theorem~\ref{th:block} with the tuple in Lemma~\ref{lem:degrees}. The same tensors over $\F_q$ have exactly the specified failures.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
It remains only to produce a counterexample in each order $d\ge3$ over each finite field. Take $J=\{1\}$ in Theorem~\ref{th:degrees}.
\end{proof}

\subsection{Bounds on the size of an auxiliary}

Let $h=\max J$ for a nonempty failure set $J$, and let $b=\dim W^0$ in the construction. The distinct roots of one irreducible of degree $e$ over a finite field are its $e$ conjugates. The degree of the product of all the chosen irreducibles is therefore the number of elements of degree belonging to $J$ in the algebraic closure. In particular
\[
          q^h\le b\le\sum_{e\in J} q^e<2q^h .
\]
For the first inequality we used closure under divisors. To get the strict upper bound one may sum the geometric series from $1$ to $h$ with $q\ge2$.

The strengthened estimate after Lemma~\ref{lem:rankaux} shows that the auxiliary dimensions $n_i=mb$ suffice if
\[
             m^d/3>hd\,m^2 b^2+\log_q\abs J.
\]
For example one may take
\[
 m=1+\left\lceil
       (3hd\, b^2+3\log_q\abs J)^{1/(d-2)}
       \right\rceil .
\]
The larger principal dimension $N$ need only satisfy the two bounds in Lemma~\ref{lem:force}, with each probability less than $1/2$. Thus if $d$ is fixed, the auxiliary dimensions in this construction are at most a constant depending on $d$ times
\[
              h^{1/(d-2)} q^{hd/(d-2)}.
\]
By \eqref{eq:necessary} the largest auxiliary dimension in \emph{any} such example is at least $1+(q^h-1)/d$. The gap in these bounds is largest at order three. Neither counting argument relies on an unspecified change of field in the construction of the tensors.

\begin{ex}[Nonmonotonicity in the degree]
For the set $J=\{1,2,3,4,6,12\}$ the chosen product of irreducibles is precisely $t^{q^{12}}-t$, since the displayed set consists of the divisors of $12$. Thus $b=q^{12}$. The comparison works over $k_5$, fails over $k_6$ and again works over $k_7$. Increasing cardinality alone cannot serve as a monotonicity test before the dimension threshold is reached.
\end{ex}

\subsection{Field extensions and repeated sums}

A successful extension comparison also gives a comparison over the base field at the cost of repetitions. We record a general elementary estimate and a separate, smaller repetition count when a product-one rational family is available.

\begin{prop}[Coordinate descent]\label{prop:descent}
Suppose $S\Rr_L T$ for an extension of degree $e$ over $k$. Then $e^{d-1}$ copies of $S$ in direct sum restrict to $T$ over $k$.
\end{prop}
\begin{proof}
Take a basis $a_1,\ldots,a_e$ of $L$ over $k$ and a $k$-linear functional $\ell:L\to k$ with $\ell(1)=1$. Write the local maps as $M_i=\sum_j a_j M_{ij}$, with $M_{ij}$ over $k$. Apply $\ell$ entrywise to the tensor equation. For fixed $j_1,\ldots,j_{d-1}$ use $M_{i j_i}$ at the first $d-1$ sites and
\[
    \sum_{j=1}^e
     \ell(a_{j_1}\cdots a_{j_{d-1}}a_j) M_{dj}
\]
at the last site. Summing these local images of $S$ gives $T$. Such a sum is a single local image of a direct sum by using the maps for each term on its own input block.
\end{proof}

Another bound can be obtained without an extension. It uses independent variables with the last parameter compensating the rest. It is useful when the format of the returned tensor is prescribed over a very small field.

\begin{prop}[Coefficient descent]\label{prop:coeff}
Suppose $S\ds C\Rr T\ds C$ over $k$. Write $s_i=s_i(C)$ and number the sites with $s_d=\min_i s_i$. Then $1+s_d$ copies of $S$ in direct sum restrict to $T$ over $k$.
\end{prop}
\begin{proof}
First pass to the supports. Work over the rational function field in $d-1$ variables $z_1,\ldots,z_{d-1}$ and put $w=\prod_{i<d}z_i$. At the first $d-1$ sites take $c_i=1/z_i$. At the last take $c_d=w$. By Lemma~\ref{lem:transfer} the resulting tensor is $T$. Clear denominators, using
\[
  f_i(z_i)=\det(I-z_i F_i)\quad(i<d),
  \qquad g(w)=\det(wI-F_d).
\]
The result is
\begin{equation}\label{eq:cleared}
 \left(\ten_{i<d} P_i(z_i)\ot P_d(w)\right)S
 =\left(\prod_{i<d} f_i(z_i)\right)g(w)\,T ,
\end{equation}
where in this proof $P_i=f_i H_i$ and $P_d=gH_d$ denote polynomial matrices, with degrees at most $s_i$ in their individual arguments. This follows from the adjugate formula, with a constant matrix at a site of auxiliary dimension zero.

Let $j$ be the least degree with nonzero coefficient $g_j$ in $g$. Take the coefficient of $\prod_{i<d} z_i^j$ in \eqref{eq:cleared}. The right side is $g_j T$, as $f_i(0)=1$. On the left a term from $P_d$ of degree $u$ can contribute only if $0\le u\le j$, and then every other factor must have degree $j-u$. Thus in fact \emph{at most $j+1$} local images of $S$ suffice. Divide the last maps by $g_j$. Since $j\le s_d$, this proves the stated bound.
\end{proof}

\begin{cor}\label{cor:copies}
If the last block of the reduced witness has zero as an eigenvalue of algebraic multiplicity $j$, then
\[
            S^{\ds(1+j)}\Rr T .
\]
The exponent here denotes a number of direct summands. This follows from the coefficient chosen in the proof. In particular only the multiplicity at one site is needed.
\end{cor}

The calculation underlying Corollary~\ref{cor:copies} explains a feature of the rational family. The singular part at the compensating site has only a single degree index even when the other parameters are independent. This permits a direct coefficient extraction over the ground field. The method also works for a common solution on a finite list, using the aggregate supports at each site, since both the denominator and the selected coefficient are common to the list.

\section{Cancellation over semilocal rings}\label{sec:rings}

We give a consequence for finite free modules. The ring statement also distinguishes cancellation from a claim about clearing denominators in an arbitrary field solution.

Let $R_0$ be a nonzero commutative ring with identity. In this section all tensors and maps use finite free $R_0$-modules with specified bases. The implication in Theorem~\ref{th:main} is then a statement about systems of polynomial equations with coefficients in $R_0$. Reduction modulo any maximal ideal preserves a solution. Conversely a solution over the residue field need not lift. Our positive result will use the actual augmented maps over $R_0$.

\begin{thm}\label{th:semi}
Let $d\ge3$ and suppose $R_0$ is semilocal, meaning that it has finitely many maximal ideals. Then cancellation holds for every triple of order $d$ over $R_0$ if and only if every residue field is infinite. For an arbitrary commutative ring, the existence of a finite residue field already implies failure.
\end{thm}
\begin{proof}
First suppose $R_0$ is semilocal and every residue field is infinite. Start with a witness to the augmented restriction. For each maximal ideal $\mathfrak m$, reduce the lower right blocks modulo $\mathfrak m$. Proposition~\ref{prop:regular} supplies nonzero parameters of product one avoiding all corresponding singularities in $R_0/\mathfrak m$. Use the Chinese remainder theorem to choose lifts $c_1,\ldots,c_{d-1}$ satisfying these specifications simultaneously. Distinct maximal ideals are comaximal. Each lift is a unit because it avoids every maximal ideal. Define
\[
                 c_d=(c_1\cdots c_{d-1})^{-1}.
\]
It then has the prescribed residue in every field. For each $i$ the determinant of $c_i I-F_i$ is a unit by the same criterion. Invert the matrices by the adjugate formula. The identity \eqref{eq:raw} and its elimination using \eqref{eq:transfer} hold over the ring, since their proof only multiplies and adds maps and uses these inverses.

Conversely let $R_0/\mathfrak m$ be a finite field. Use the construction \eqref{eq:construct} for $J=\{1\}$ over this field. Lift the entries of $T,C,B_i,F_i$ to $R_0$ in any manner. \emph{Define} the lifted $S$ by \eqref{eq:construct} over $R_0$ with these lifted entries. Its reduction is the prescribed $S$. The block identity of Lemma~\ref{lem:explicit} is an exact solution over $R_0$. A solution of the smaller comparison would reduce to one over the residue field. This is impossible.
\end{proof}

The negative argument applies, for instance, over $\mathbb Z$ and over the ring of integers of a nonarchimedean local field with finite residue field. Over $\mathbb Z$ it yields an integral augmented restriction for which the smaller restriction has a rational solution but no integral solution. In a different direction, any ring containing an infinite field and having only finitely many maximal ideals satisfies the positive criterion. For example, the argument permits nilpotent coefficients in a finite-dimensional commutative algebra over an infinite field. In that example there are only finitely many maximal ideals, since the Chinese remainder map onto the product of any finite collection of distinct residue fields bounds their number by the dimension of the algebra.

\section{Local maps on the unit circle}\label{sec:circle}

We now work over $\C$ in finite-dimensional Hilbert spaces. For a linear operator $M$, a contraction means $M^*M\preceq I$. Here $X\preceq Y$ means $Y-X$ is positive semidefinite. An isometry means $M^*M=I$. The operator norm is denoted $\opn M$. Direct sums use the Hilbert norm, and the norm of a tensor is the square root of the sum of squares of its coefficients in orthonormal bases.

We suppress the site index. Fix a contraction
\[
 M=\bmat{A}{B}{E}{F}: U\ds W\longrightarrow V\ds W.
\]
In this section, $E$ denotes a matrix block. It will later denote a real budget when the blocks are no longer in use. Call $z\in\T=\{z\in\C: \abs z=1\}$ regular if $I-zF$ is invertible. Only finitely many points are excluded. Define
\[
 L(z)=zB(I-zF)^{-1},\qquad
 P(z)=[\,I\ \ L(z)\,],\qquad
 H(z)=A+L(z)E .
\]
Use $dm(z)$ for normalized angular measure on $\T$. Values at the exceptional points in any integral may be chosen arbitrarily.

\begin{lem}\label{lem:contract}
At a regular point $z$ of the unit circle, $H(z)$ is contractive. If $M$ is an isometry, so is $H(z)$.
\end{lem}
\begin{proof}
For $u\in U$ set $w=z(I-zF)^{-1}Eu$. Then $Eu+Fw=z^{-1}w$. Consequently
\begin{equation}\label{eq:unit}
 M\col{u}{w}=\col{H(z)u}{z^{-1}w}.
\end{equation}
The auxiliary coordinate has the same norm on the two sides of the contraction inequality. Subtracting its squared norm gives $\nr{H(z)u}\le\nr u$. If $M$ preserves norms we have equality for every $u$.
\end{proof}

The last lemma does not give a pointwise bound on $\opn{L(z)}$ uniform in the block map. Indeed, in a two-dimensional real rotation with scalar $F=t\in(0,1)$ and $\abs B=\sqrt{1-t^2}$ one has
\[
       \abs{L(1)}=\sqrt{\frac{1+t}{1-t}} .
\]
The averaged bound that we need is uniform. We give a direct proof to account for the possibility of boundary spectrum.

\begin{lem}[One-site averages]\label{lem:averages}
The following identities and inequalities hold with the above conventions:
\begin{align}
 \int_{\T}L(z)\,dm(z)&=0,\label{eq:zero}\\
 \int_{\T}L(z)^*L(z)\,dm(z)&=
      \sum_{j\ge0}(F^*)^j B^*B F^j\preceq I_W,\label{eq:sumL}\\
 \int_{\T}P(z)^*P(z)\,dm(z)&\preceq I_{V\ds W},\label{eq:sumP}\\
 \int_{\T}\opn{P(z)}^2\,dm(z)&\le1+\dim W.\label{eq:op}
\end{align}
\end{lem}
\begin{proof}
Testing the contraction on vectors $(0,w)$ gives $B^*B+F^*F\preceq I_W$. In particular $\opn F\le1$. For each integer $N\ge0$,
\begin{align*}
 \sum_{j=0}^N(F^*)^j B^*BF^j
  &\preceq\sum_{j=0}^N(F^*)^j(I-F^*F)F^j\\
  &=I-(F^*)^{N+1}F^{N+1}\preceq I.
\end{align*}
Taking traces gives $\sum_{j\ge0}\nr{BF^j}_{\rm HS}^2\le\dim W$, where the Hilbert--Schmidt norm is the square root of the trace of the adjoint product. By orthogonality of the characters $z^{j+1}$ and completeness of $L^2$, the series
\begin{equation}\label{eq:fourier}
       \sum_{j\ge0} z^{j+1} BF^j
\end{equation}
converges in this matrix-valued $L^2$ space. Call its limit $L_0$.

For $0<\rho<1$ the series with $z$ replaced by $\rho z$ converges in operator norm uniformly on the circle and sums to $L(\rho z)$ by the geometric series. Its squared $L^2$ distance to $L_0$ is
\[
     \sum_{j\ge0}(1-\rho^{j+1})^2\nr{BF^j}_{\rm HS}^2 .
\]
This tends to zero by dominated convergence for a summable series. Choose a sequence $\rho_n\uparrow1$ on which the squared distances are summable. Tonelli's theorem gives pointwise convergence along that sequence outside a null set. At each regular point the rational expression tends to $L(z)$ by continuity of inversion. Thus $L_0=L$ almost everywhere, without any assumption of strict contractivity of $F$.

Every partial sum in \eqref{eq:fourier} has mean zero. Taking its limit proves \eqref{eq:zero}. Applying the partial sums to a fixed vector $w$, taking squared $L^2$ norms and using orthogonality gives
\[
 \int_\T\nr{L(z)w}^2 dm(z)
       =\sum_{j\ge0}\nr{BF^j w}^2\le\nr w^2 .
\]
This proves \eqref{eq:sumL} as an identity and inequality of quadratic forms. The off-diagonal blocks of $P^*P$ have mean zero by \eqref{eq:zero} and its adjoint, giving \eqref{eq:sumP}. Finally
\[
 P(z)P(z)^*=I_V+L(z)L(z)^*,
\quad \opn{P(z)}^2\le1+\tr(L(z)^*L(z)).
\]
Taking the integral and the trace of \eqref{eq:sumL} proves \eqref{eq:op}.
\end{proof}

Two features of the estimates differ. Inequality \eqref{eq:sumP} controls the squared norm of the image of a fixed vector with constant one. Inequality \eqref{eq:op} allows the vector to vary with $z$, at a cost that depends on the state space $W$. We will need \eqref{eq:op} at only one site.

\subsection{A refinement for a given witness}

The dependence on $\dim W$ in \eqref{eq:op} can be improved for some block maps. Define the positive operator
\[
       Q_M=\sum_{j\ge0}(F^*)^j B^*B F^j.
\]
Its kernel consists precisely of the vectors $w$ for which $BF^jw=0$ for all $j\ge0$. In finite dimension it suffices to test $0\le j<\dim W$ by the Cayley--Hamilton theorem. Thus
\begin{equation}\label{eq:trace}
       \int_\T\opn{P(z)}^2 dm(z)
       \le1+\tr Q_M
       \le1+\rk Q_M\le1+\dim W .
\end{equation}
The middle inequality uses $0\preceq Q_M\preceq I_W$. If $M$ is an isometry then $B^*B=I-F^*F$, and
\[
       Q_M=I-\lim_{n\to\infty}(F^*)^n F^n .
\]
The limit exists by monotonicity of the positive matrices in finite dimension. These formulas use the actual coupling blocks of the witness. They can be applied before any minimization over witnesses.

\section{The sharp error law}\label{sec:sharp}

We first work with ambient dimensions. Relabel the sites so that site $d$ is the one at which we wish to incur the dimension cost. It need not be the last site in the original tensor product. Put the probability measure of the first $d-1$ independent uniform phases on the set
\[
 \{(z_1,\ldots,z_d)\in\T^d:z_1\cdots z_d=1\}
\]
by taking $z_d=(z_1\cdots z_{d-1})^{-1}$. The last phase is uniform because Haar measure is invariant under multiplication and inversion. Permuting the factors gives the same law. Equivalently, any $d-1$ coordinates can be taken as free. All coordinates are regular outside a null set, since each exceptional set is finite.

\begin{prop}[Removal estimate]\label{prop:remove}
For given local contractions $M_i$ as in \eqref{eq:block} let $R$ denote the residual from Section~\ref{sec:transfer}. Then
\begin{equation}\label{eq:witness}
 \Dt(S,T)\le
    \min_i\sqrt{1+\tr Q_{M_i}}\,\nr R .
\end{equation}
If every $M_i$ is an isometry, the same estimate holds for $\Di(S,T)$.
\end{prop}
\begin{proof}
At each regular tuple Lemma~\ref{lem:contract} makes $H_i(z_i)$ admissible for the smaller problem. Lemma~\ref{lem:transfer} applied with $c_i=1/z_i$ gives the pointwise estimate
\[
        \Db(S,T)\le\nr{(\ten_i P_i(z_i))R}.
\]
Put
\[
 Y=(P_1(z_1)\ot\cdots\ot P_{d-1}(z_{d-1})\ot I)R ,
\]
where the identity keeps the last factor in $V_d\ds W_d$. By independence,
\begin{equation}\label{eq:indep}
 \E\nr Y^2
  =\ip{R}{\left(\ten_{i<d}\E(P_i^*P_i)\ot I\right)R}
   \le\nr R^2.
\end{equation}
For the equality expand in fixed bases. All matrix entries of each $P_i^*P_i$ are integrable by Lemma~\ref{lem:averages}, and the factors are independent. For the inequality each averaged positive operator lies below the identity, so its tensor product with the others does also.

Now average the pointwise bound on $\Db$. By Cauchy--Schwarz,
\begin{align}
 \Db(S,T)&\le \E\!\left[\opn{P_d(z_d)}\nr Y\right]\notag\\
   &\le\left(\E\opn{P_d(z_d)}^2\right)^{1/2}
                \left(\E\nr Y^2\right)^{1/2}\notag\\
   &\le \sqrt{1+\tr Q_{M_d}}\,\nr R .\label{eq:cs}
\end{align}
The first factor on the second line uses just the marginal law of $z_d$. There is no independence assertion about $P_d(z_d)$ and $Y$. Relabeling proves the minimum over sites.
\end{proof}

The use of the first moment of the product in \eqref{eq:cs} is important. A direct estimate of its second moment by the product of the averaged operators would require an independence which fails on the product-one torus. For $d=2$, for instance, $z_2$ is the inverse of the only free parameter.

\subsection{Removing unused directions for isometries}

For contractions, compressing the auxiliary input and output to the supports of $C$ preserves contractivity. Because the target lies in the reduced tensor product, the projection cannot increase the residual. For isometries, compression alone need not preserve admissibility. Instead we use an overlap maximization principle.

\begin{lem}\label{lem:overlap}
Suppose $\dim U_i\le\dim V_i$ for each $i$. For any $S,T$ the maximum
\[
 \Lambda(S,T)=
 \max_{\opn{A_i}\le1}
       \operatorname{Re}\ip{T}{(\ten_i A_i)S}
\]
can be attained by isometries. Moreover
\begin{equation}\label{eq:overlap}
       \Di(S,T)^2=\nr S^2+\nr T^2-2\Lambda(S,T).
\end{equation}
\end{lem}
\begin{proof}
Use inner products linear in the second variable. At fixed values of the other maps the objective is the real part of a linear functional on the remaining matrix. Write that functional as $\tr(G^*A_i)$ in orthonormal bases and choose a singular value decomposition
\[
              G=\sum_j s_j f_j e_j^*.
\]
Here $s_j$ are the positive singular values, counted with multiplicity. Contractivity gives
\[
 \operatorname{Re}\tr(G^*A_i)=
       \sum_j s_j\operatorname{Re}\ip{f_j}{A_i e_j}
       \le\sum_j s_j .
\]
An isometry sending $e_j$ to $f_j$ attains equality. Extend the two orthonormal systems as needed, which is possible by the dimension condition. The argument also works for the zero functional. Starting at a maximizing tuple of contractions, replace the maps by isometries one at a time without decreasing the objective. The maximum cannot increase, so the final tuple still attains it. Expansion of the squared error for isometries gives \eqref{eq:overlap}.
\end{proof}

\begin{prop}\label{prop:support}
Replacing every $W_i$ by $\mathcal W_i(C)$ preserves both errors for the augmented comparison.
\end{prop}
\begin{proof}
Let $\iota_i$ and $\pi_i$ be respectively inclusion of the reduced input and orthogonal projection to the reduced output, acting identically on $U_i$ and $V_i$. For any tuple $M_i$ the reduced maps $\pi_i M_i\iota_i$ have the same overlap with the target as the original maps. This follows by moving the orthogonal projection to the target and using that both tensors already lie in the reduced spaces. Every tuple of contractions reduces to contractions, and every reduced contraction extends by zero. Thus the maximum overlap over contractions is unchanged. The two tensor norms are unchanged as well, and the isometry dimension conditions are equivalent before and after compression. Equation~\eqref{eq:overlap} proves the assertion for isometries.

For contractions the reduction does not increase error by orthogonal projection, and extension by zero preserves the error of the reduced maps. These two inequalities give equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:metric}]
Apply Proposition~\ref{prop:support}, then Proposition~\ref{prop:remove} to a minimizing tuple for the reduced augmented comparison. The estimate $\tr Q_{M_i}\le\dim\mathcal W_i(C)$ gives the lower bound. For the upper bound extend any minimizing tuple for $S,T$ by identity maps on the $W_i$. Such an extension preserves isometries as well as contractions. Its error is precisely the primary error.

For the example after Theorem~\ref{th:metric}, the flattenings have rank $r$ because the $r$ nonzero auxiliary coefficients have mutually orthogonal input and output vectors in each flattening. The cyclic permutation is unitary. Its image places $c_r$ in coordinate zero and $c_{j-1}$ in coordinate $j$ for $1\le j\le r$, using $c_0=a$. The target has $b$ in coordinate zero and $c_j$ in coordinate $j$. Every difference has magnitude $(b-a)/(1+r)$. This attains the lower bound simultaneously for the contraction and isometry errors.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Latex,x=1.52cm,y=.82cm]
\foreach \i/\lab in {0/a,1/c_1,2/c_2,3/c_3,4/c_4}{
 \node[ink] (a\i) at (\i,2) {$\lab$};
}
\foreach \i/\lab in {0/b,1/c_1,2/c_2,3/c_3,4/c_4}{
 \node[ink] (b\i) at (\i,0) {$\lab$};
}
\foreach \i/\j in {0/1,1/2,2/3,3/4}{
 \draw[->,sea,thick] (a\i)--(b\j);
}
\draw[->,clay,thick,rounded corners=5pt]
    (a4)--(4.52,2)--(4.52,-.62)--(0,-.62)--(b0);
\node[anchor=east,font=\small] at (-.35,2) {Input};
\node[anchor=east,font=\small] at (-.35,0) {Target};
\end{tikzpicture}
\caption{A simultaneous cyclic shift at each site when $r=4$. Each arrow joins amplitudes that differ by the same amount. The squared error is the sum over the five arrows.}
\end{figure}

\subsection{Consequences for exact and approximate maps}

For fixed finite-dimensional data zero error implies the existence of exact maps of the specified class. Thus an exact augmented isometry restriction always gives an exact smaller isometry restriction. This also follows directly from the transfer formula on regular phases. The quantitative theorem gives more when the error is positive. For $\Db(S,T)>0$, an augmented error at most $\varepsilon>0$ requires
\[
        \min_i s_i(C)\ge
        \left(\frac{\Db(S,T)}{\varepsilon}\right)^2-1 .
\]
In particular an error tending to zero for a fixed pair with positive primary error forces \emph{every} auxiliary flattening rank to diverge. The cyclic examples show the order of this necessary dimension growth is attained for scalar pairs. Section~\ref{sec:budget} adds a second resource constraint.

When the norms of $S$ and $T$ differ, reverse triangle inequalities give another restriction. For isometries one has
\[
 \Di(S\ds C,T\ds C)
 \ge\left|\sqrt{\nr T^2+\nr C^2}
             -\sqrt{\nr S^2+\nr C^2}\right|.
\]
For contractions one may omit the absolute value and take the positive part of the displayed difference. In particular neither error can tend to zero with bounded auxiliary norm when $\nr T>\nr S$. For $\nr S=\nr T$ these norm estimates are vacuous. The rank estimate still applies.

\section{Several comparisons and small tails}\label{sec:families}

\subsection{Common local maps}

Let $S=(S_\alpha)_{\alpha=1}^t$ and $T=(T_\alpha)_{\alpha=1}^t$ be lists in fixed formats. Require one tuple of local maps to work for the entire list and measure the error
\begin{equation}\label{eq:list}
 \Db^{(t)}(S,T)=
  \min_{(A_i)}
  \left(\sum_{\alpha=1}^t
  \nr{(\ten_i A_i)S_\alpha-T_\alpha}^2\right)^{1/2}
\end{equation}
under either of our admissibility conditions. If the list $C$ also has a fixed format, let
\[
      W_i'=\sum_{\alpha=1}^t \mathcal W_i(C_\alpha).
\]
The direct sum of lists is taken entry by entry. In particular all $C_\alpha$ may be different and their supports need not coincide.

\begin{thm}\label{th:list}
The two-sided bounds in Theorem~\ref{th:metric} hold for \eqref{eq:list} with $r=\min_i\dim W_i'$. They also hold for positive weighted sums of squared errors, using the same weights on the augmented and original lists.
\end{thm}
\begin{proof}
For the lower bound choose a minimizing tuple of enlarged maps. The same phases produce common maps $H_i$ in \eqref{eq:reduced} for every entry. Regard the residual as a vector in the tensor product of the output spaces with an extra factor $\C^t$, with the list index as its orthogonal coordinate. All the operators $P_i$ act with the identity on this factor. Neither \eqref{eq:indep} nor \eqref{eq:cs} changes, since the last operator norm is unaffected by tensoring with the identity. This proves the estimate in the ambient dimensions.

For the support reduction, every input and output lies in the corresponding reduced tensor product using $W_i'$. For isometries expand the sum of squared errors. The part to maximize is the sum of real overlaps, still real linear in any one map at the other fixed maps. Lemma~\ref{lem:overlap} and Proposition~\ref{prop:support} apply with that sum. For contractions project and extend as before. The upper bound follows by adjoining the identity to each chosen map. Positive weights can be absorbed by scaling each triple by the square root of its weight.
\end{proof}

\begin{cor}[Subspace comparison]\label{cor:subspace}
Let $\mathcal H$ be a finite-dimensional Hilbert space and let $S,T,C$ be linear maps from $\mathcal H$ into the three fixed tensor formats. Define
\[
  D_{\mathrm{HS}}(S,T)=
  \min_{(A_i)}\nr{(\ten_i A_i)S-T}_{\mathrm{HS}}
\]
with either local admissibility condition, and use pointwise direct sums on $\mathcal H$. Then Theorem~\ref{th:metric} holds for this error with $r$ the smallest dimension of the local supports of $\im C$.
\end{cor}
\begin{proof}
Evaluate on an orthonormal basis of $\mathcal H$ and use Theorem~\ref{th:list}. The sum of the supports of the images of the basis is precisely the sum of supports over all vectors in $\im C$ by linearity of contraction.
\end{proof}

The conclusion does not require optimizing a separate tuple on each vector of the subspace. Replacing the Hilbert--Schmidt norm by the operator norm on $\mathcal H$ gives, by norm comparison, the lower bound
\[
 D_{\mathrm{op}}(S\ds C,T\ds C)
 \ \ge\
 \frac{D_{\mathrm{op}}(S,T)}{\sqrt{(1+r)\dim\mathcal H}}
\]
when $\mathcal H\ne0$. Indeed $\opn A\le\nr A_{\rm HS}\le\sqrt{\dim\mathcal H}\opn A$, and both inequalities pass to the infima over the same maps. We make no sharpness claim for that conversion.

\subsection{Approximation by a smaller auxiliary}

For either error in fixed formats, the triangle inequality gives
\begin{equation}\label{eq:lipschitz}
 \abs{\Db(S,T)-\Db(S',T')}
        \le\nr{S-S'}+\nr{T-T'} .
\end{equation}
For a fixed tuple the corresponding tensor map has operator norm at most one. Apply it to $S-S'$, add and subtract the target difference, and minimize in the two directions. In particular, replacing a returned summand by $C'$ costs at most $2\nr{C-C'}$ in the error. This estimate has no dimension factor.

For a fixed site $i$, let the singular values of the mode-$i$ flattening of $C$ be $\sigma_{i,1}\ge\sigma_{i,2}\ge\cdots\ge0$, extending by zeros. Define
\[
   \tau_{i,k}(C)=\left(\sum_{j>k}\sigma_{i,j}^2\right)^{1/2}.
\]
Projecting at site $i$ onto the first $k$ left singular directions in the representation with that site on the left gives a tensor $C'$ of one-site rank at most $k$ and $\nr{C-C'}=\tau_{i,k}(C)$. This is the usual singular value truncation~\cite{EY,Bhatia}.

\begin{cor}[Tail estimate]\label{cor:tail}
For every $k\ge0$ and every site $i$,
\begin{equation}\label{eq:tail}
 \Db(S\ds C,T\ds C)\ge
 \frac{\Db(S,T)}{\sqrt{1+k}}-2\tau_{i,k}(C).
\end{equation}
\end{cor}
\begin{proof}
Use Theorem~\ref{th:metric} with $C'$ in the original ambient spaces and then \eqref{eq:lipschitz}. The one-site truncation suffices since the minimum of the auxiliary ranks is at most $k$.
\end{proof}

For example, suppose $\Db(S,T)=\delta>0$ and a sequence of enlarged comparisons has errors tending to zero. At every fixed $k$ and at every site the limit inferior of the corresponding tails is at least $\delta/(2\sqrt{1+k})$. Arbitrarily many arbitrarily small coefficients need not allow much improvement. A suitable test is to choose one $k$ at which the tail is small relative to the original error.

\subsection{Separable Hilbert spaces}

There is also a version for an infinite-dimensional returned tensor. We state it for finite-dimensional primary spaces. Let each $W_i$ be a separable Hilbert space and let $C$ belong to their completed Hilbert tensor product. Define the two errors with infima over bounded linear maps of the stated types. The mode-$i$ flattening is a Hilbert--Schmidt operator from the conjugate of the other factors to $W_i$. It has singular values with square-summable sequence. We continue to assume $\dim U_i\le\dim V_i$ in the isometric comparison.

\begin{prop}\label{prop:infinite}
Inequality \eqref{eq:tail} holds in this setting. In particular if for some site
\begin{equation}\label{eq:tailcondition}
       \liminf_{k\to\infty}\sqrt{1+k}\,\tau_{i,k}(C)=0,
\end{equation}
zero infimum error in the augmented comparison implies exact conversion in the primary comparison by the chosen class of maps.
\end{prop}
\begin{proof}
Suppose first that $C$ is supported in the tensor product of finite-dimensional subspaces $Y_i\subseteq W_i$. For contractions, compressing all auxiliary inputs and outputs to the $Y_i$ gives contractions and cannot increase the error. Conversely extend any reduced maps by zero on the orthogonal complements. The errors coincide.

For isometries, compress a tuple of isometries to the reduced spaces. The result is a tuple of contractions with unchanged overlap, since the two given tensors lie in the reduced spaces. Lemma~\ref{lem:overlap} supplies finite-dimensional isometries with at least that overlap. The original tensor norms are unchanged and the norm of the source is preserved by both tuples of isometries, giving the desired comparison of errors. Conversely any finite isometry tuple extends by identity on the complementary auxiliary spaces. This proves equality of the two infima with the finite-space minima.

Now project $C$ at site $i$ onto its first $k$ singular directions, giving $C'$. Approximate $C'$ in norm by tensors supported on finite-dimensional subspaces in every other factor, retaining the same $k$-dimensional subspace at site $i$ or a smaller one. The approximation exists by density of the algebraic tensor product. The preceding argument and Theorem~\ref{th:metric} give the lower bound $\Db(S,T)/\sqrt{1+k}$ for each of these finite tensors. Inequality \eqref{eq:lipschitz}, valid also for infima, gives the same bound with $C'$ and then proves \eqref{eq:tail} for $C$.

If the augmented infimum is zero, multiply \eqref{eq:tail} by $\sqrt{1+k}$ and take the lower limit in \eqref{eq:tailcondition}. The primary error is zero, and its minimum is attained in the finite primary spaces.
\end{proof}

One convenient sufficient condition for \eqref{eq:tailcondition} is summability of the singular values at one site. In fact for a decreasing summable sequence $\sigma_j$, one has $k\sigma_{k+1}\to0$ by summing the preceding half block. Also
\[
         k\sum_{j>k}\sigma_j^2
           \le k\sigma_{k+1}\sum_{j>k}\sigma_j\longrightarrow0 .
\]
The sufficient condition thus covers trace-class flattenings without imposing finite dimension on any site. A general Hilbert--Schmidt sequence need not obey \eqref{eq:tailcondition}. For instance, singular values $1/j$ have squared tail of order $1/k$. This observation concerns the scope of the estimate and does not give a failure of cancellation.

\section{Singular values and orthogonal decompositions}\label{sec:sv}

We turn to the metric question with simultaneous bounds on auxiliary dimension and norm. The first step is a lower bound from any chosen matrix flattening. We give details of the matrix argument because the contraction version is one-sided, whereas the isometry version uses absolute differences. Distinguishing the two is essential even for scalar data with decreasing amplitude.

\subsection{Two matrix inequalities}

Write $\sigma_j(X)$ for the singular values of a complex matrix in decreasing order, extended by zeros. For real $t$, set $t_+=\max(t,0)$. The matrix norm in the next lemma is the Hilbert--Schmidt norm.

\begin{lem}\label{lem:mirsky}
For complex matrices $X,Y$ of the same shape,
\begin{equation}\label{eq:mirsky}
   \nr{X-Y}_{\mathrm{HS}}^2
     \ge \sum_j\left(\sigma_j(X)-\sigma_j(Y)\right)^2 .
\end{equation}
If $P,Q$ are rectangular contractions of compatible sizes, then
\begin{equation}\label{eq:singineq}
       \sigma_j(PXQ^{\mathsf T})\le\sigma_j(X).
\end{equation}
For isometries $P,Q$ equality holds in \eqref{eq:singineq}.
\end{lem}
\begin{proof}
For \eqref{eq:mirsky}, the Hilbert--Schmidt case of the singular-value perturbation inequality~\cite{Mirsky}, use singular value expansions
\[
       X=\sum_i x_i u_i v_i^*,\qquad
       Y=\sum_j y_j a_j b_j^*
\]
in decreasing order. The four systems of singular vectors are orthonormal in their respective spaces. Consequently
\begin{align*}
 \operatorname{Re}\tr(X^*Y)
 &\le \sum_{i,j} x_i y_j p_{ij},\\
 p_{ij}&=\tfrac12\big(\abs{\ip{u_i}{a_j}}^2+
                         \abs{\ip{v_i}{b_j}}^2\big).
\end{align*}
This uses $2xy\le x^2+y^2$ on the two absolute inner products. All entries of $p$ are nonnegative and every row and column sum is at most one. Thus the sum on an initial rectangle of dimensions $s,t$ is at most $\min(s,t)$. Write each decreasing sequence as a nonnegative combination of indicators of initial intervals by successive differences. The rectangle estimate implies $\sum_{i,j} x_i y_j p_{ij}\le\sum_i x_i y_i$, since the diagonal pairing attains $\min(s,t)$ on each pair of indicators. Expand the squared error to obtain \eqref{eq:mirsky}.

For \eqref{eq:singineq} use the identity
\[
      \sigma_j(X)=\min_{\rk Z<j}\opn{X-Z}.
\]
One inequality follows by truncating the singular value expansion after $j-1$ terms. For the other, if $j$ is at most the rank, the span of the first $j$ right singular vectors meets $\ker Z$ in a nonzero vector. On a unit vector in this intersection the norm of $X-Z$ is at least $\sigma_j(X)$. The zero case is immediate. Now approximate $PXQ^{\mathsf T}$ by $PZQ^{\mathsf T}$. Rank cannot increase, and $\opn{Q^{\mathsf T}}=\opn Q$ even over $\C$. This gives \eqref{eq:singineq}. For isometries apply the inequality once more with the adjoints to recover $X$.
\end{proof}

Fix a nonempty proper subset $I$ of sites. Flatten tensors across $I$ and its complement using product bases on both sides. Write $s_j,t_j$ for the ordered singular values of $S,T$ in this flattening. The action of local maps becomes $X\mapsto PXQ^{\mathsf T}$, where $P,Q$ are the two products of local maps. The flattening preserves the Hilbert norm and the hypotheses on those products in Lemma~\ref{lem:mirsky} hold.

\begin{cor}\label{cor:cut}
For every such cut,
\[
 \Dt(S,T)^2\ge\sum_j(t_j-s_j)_+^2,\qquad
 \Di(S,T)^2\ge\sum_j(t_j-s_j)^2 .
\]
\end{cor}
\begin{proof}
Use \eqref{eq:mirsky} on the image and the target. If $s_j<t_j$, contraction cannot increase the $j$th singular value beyond $s_j$. For isometries each singular value is preserved.
\end{proof}

\subsection{When the lower bound is exact}

Suppose the two tensors separately admit decompositions
\[
 S=\sum_j s_j u_{1j}\ot\cdots\ot u_{dj},\qquad
 T=\sum_j t_j v_{1j}\ot\cdots\ot v_{dj}
\]
with positive nonincreasing coefficients and orthonormal vectors in each site of each tensor. The lengths of the two sums can differ. These are orthogonally decomposable tensors. For background on the algebraic structure of such tensors see~\cite{Odeco}. The coefficients agree with the singular values across \emph{every} nontrivial cut because the grouped product vectors on either side are orthonormal.

\begin{prop}\label{prop:odeco}
For two tensors with the indicated decompositions, both bounds of Corollary~\ref{cor:cut} are equalities.
\end{prop}
\begin{proof}
For contractions match the two lists from the start until the shorter one is exhausted. At every matched index send $u_{ij}$ to $v_{ij}$, multiplying at the first site by $\min(1,t_j/s_j)$. Send all other basis vectors to zero. The local maps are contractions and the resulting matched amplitudes are $\min(s_j,t_j)$. The unmatched output terms contribute precisely their squared amplitudes.

For isometries match the same initial segments without any attenuation. Where the source has additional terms, choose at every site orthonormal images perpendicular to the whole matched target system. There is room because $\dim U_i\le\dim V_i$. If the target has more terms there are no additional source terms. Extend each partial prescription to an isometry. The errors are orthogonal, and summing their squares gives the second formula.
\end{proof}

For scalar data with $a\le b$ and a diagonal auxiliary, the two ordered lists differ by replacing $a$ with $b$ and sorting. Every coordinate of the new list is at least the matching coordinate of the old one. Hence in this case both minima agree. This argument also shows why the reversed comparison behaves differently. For $a>b\ge0$, a contraction at a single site can realize the unaugmented smaller amplitude and leave the auxiliary alone. The isometry problem remains symmetric in the scalar amplitudes when the augmented formats are the same.

\section{The scalar norm and dimension budgets}\label{sec:budget}

\subsection{Reduction to a chain of real numbers}

Fix $0\le a<b$. Regard $a,b$ as tensors on one-dimensional primary spaces with fixed unit bases. Choose a site $i$ of the auxiliary and write $u_1,\ldots,u_s$ for its positive flattening singular values. The same list occurs on each side of the comparison except for the insertion of $a$ on the input side and $b$ on the output side, with zeros added as needed. Indeed the flattening of a direct sum is block diagonal up to extra zero rows and columns. Both parts of the cut must be nonempty for this to hold.

Let $x_1\le\cdots\le x_k$ be the sublist of the $u_j$ strictly between $a$ and $b$, in increasing order. Set $x_0=a$ and $x_{k+1}=b$. Upon sorting the two lists, common values outside $(a,b)$ can be matched exactly, including possible ties at $a,b$. The unequal part, written in increasing order, is
\[
 \begin{array}{cccccc}
      a&x_1&x_2&\cdots&x_{k-1}&x_k\\
      x_1&x_2&x_3&\cdots&x_k&b .
 \end{array}
\]
For $k=0$ the lists reduce to $a$ and $b$. Every output entry dominates its corresponding input entry. Therefore Corollary~\ref{cor:cut} gives the same lower bound for either error,
\begin{equation}\label{eq:chain}
 \Db(a\ds C,b\ds C)^2\ge \sum_{j=0}^k(x_{j+1}-x_j)^2 .
\end{equation}
The interior points obey $\sum_{j=1}^k x_j^2\le\nr C^2$. This follows from the equality of the squared Hilbert norm and the sum of squares of all singular values. The number $k$ cannot exceed the rank at the chosen site.

\begin{proof}[Proof of the finite-budget part of Theorem~\ref{th:budgets}]
If $s_1(C)\le r$ take site one in \eqref{eq:chain}. If just the minimum is bounded, take a minimizing site. This proves the lower bound in \eqref{eq:scalar}. Conversely for any admissible chain take $C=\sum_{j=1}^k x_j e_j^{\ot d}$. It obeys both budgets, and the cyclic shift on $k+1$ coordinates realizes the objective as in the sharpness example. Ties and zero coefficients cause no difficulty. The feasible finite union of compact sets has a minimum, since $k=0$ is always allowed. This gives both attainment and the asserted equality of the two error values.
\end{proof}

\begin{cor}[Threshold for full improvement]\label{cor:budget}
Put $u_j=a+j(b-a)/(r+1)$ for $1\le j\le r$. The full improvement factor $\sqrt{1+r}$ under the rank bound is attainable with budget $E$ exactly when
\[
      E^2\ge r a^2+ra(b-a)
            +\frac{r(2r+1)}{6(r+1)}(b-a)^2 .
\]
For $r\ge1$, any optimal auxiliary that attains this factor has exactly the list $\{u_1,\ldots,u_r\}$ of positive singular values at every site whose rank is at most $r$.
\end{cor}
\begin{proof}
The sum of the increments is $b-a$. By Cauchy--Schwarz their squared sum is at least $(b-a)^2/(k+1)$. Equality at the value $(b-a)^2/(r+1)$ requires $k=r$ and all increments equal. There is no rank left for singular values at or outside the endpoints. Summing the squares of the $u_j$ gives the displayed threshold. The cycle realizes it.
\end{proof}

\subsection{Solving the finite chains}

The minimization \eqref{eq:scalar} has an explicit procedure in terms of a scalar multiplier. For each $k\ge1$ and $\lambda\ge0$ let $y_j(\lambda)$ solve
\begin{equation}\label{eq:rec}
 (2+\lambda)y_j-y_{j-1}-y_{j+1}=0\quad (1\le j\le k),
 \qquad y_0=a,\quad y_{k+1}=b .
\end{equation}
We suppress $k$ in the notation. At $\lambda=0$ the solution is the linear interpolation. At $\lambda>0$ write $2\cosh\theta=2+\lambda$ with $\theta>0$. Then
\begin{equation}\label{eq:sinh}
 y_j(\lambda)=
 \frac{a\sinh((k+1-j)\theta)+b\sinh(j\theta)}
      {\sinh((k+1)\theta)}.
\end{equation}
The formula follows by substitution from the addition identities for hyperbolic sine. Uniqueness follows from the positive definiteness of the tridiagonal quadratic form below.

\begin{prop}\label{prop:procedure}
Include the chain with $k=0$ as a candidate. For $1\le k\le r$ and $E>0$, choose $\lambda=0$ when $\sum_{j=1}^k y_j(0)^2\le E^2$. Otherwise choose the unique positive $\lambda$ satisfying
\[
               \sum_{j=1}^k y_j(\lambda)^2=E^2.
\]
Keep the candidate if $a\le y_1(\lambda)\le\cdots\le y_k(\lambda)\le b$. The least objective of the kept chains equals \eqref{eq:scalar}. For $E=0$ it suffices to take $k=0$.
\end{prop}
\begin{proof}
For a vector of interior entries $x\in\R^k$, write
\[
 F_k(x)=\sum_{j=0}^k(x_{j+1}-x_j)^2
        =x^{\mathsf T}Lx-2h^{\mathsf T}x+a^2+b^2,
\]
where $L$ has diagonal two and adjacent off-diagonals $-1$, and $h=ae_1+be_k$, including $h=(a+b)e_1$ for $k=1$. The quadratic form $x^{\mathsf T}Lx$ is the sum of squared differences with both endpoints zero. It is positive definite. The unique unconstrained minimum of $F_k(x)+\lambda\nr x^2$ is $y=(L+\lambda I)^{-1}h$, precisely \eqref{eq:rec}.

In an orthonormal eigenbasis for $L$, the squared norm of $y$ is a sum of terms $h_j'^2/(\ell_j+\lambda)^2$ with $\ell_j>0$. Since $h\ne0$, it is continuous, strictly decreasing to zero. This proves existence and uniqueness of the stated multiplier. For each $x$ with $\nr x\le E$ we have
\[
 F_k(x)\ge F_k(y)+\lambda(\nr y^2-\nr x^2)\ge F_k(y).
\]
Thus $y$ uniquely minimizes $F_k$ on the full ball, without imposing the order constraints.

It remains to justify discarding a $k$ for which $y$ is outside the ordered region. Among all optimal feasible chains take one with as few interior entries as possible. If two consecutive points, including endpoints, coincide, remove a repeated interior value. This preserves the objective and does not increase the norm. Hence either $k=0$ or all inequalities in the chain are strict. In the latter case, if this chain differed from the ball minimizer $y$, moving a sufficiently small positive fraction of the way to $y$ would keep all order inequalities strict, stay in the ball by convexity, and lower the objective. This contradicts optimality. When $E=0$ every interior entry would have to vanish, and can occur only for $a=0$ where repetitions of the initial value may be removed.
\end{proof}

\begin{ex}[One auxiliary direction]
For $r=1$ the minimum squared error is $(b-a)^2$ if $E\le a$. For $a<E<(a+b)/2$ it is
\[
             (E-a)^2+(b-E)^2 .
\]
For $E\ge(a+b)/2$ it is $(b-a)^2/2$. In particular a single direction can be useless in the small-budget regime even when $E>0$. When $a>0$ the argument extends to arbitrary $r$ with $E\le a$, because no singular value can lie strictly inside $(a,b)$.
\end{ex}

\subsection{Large rank at fixed norm}

For $a>0$ and a fixed budget, the optimum stabilizes after finitely many ranks. Indeed, a chain without repeated endpoints must spend more than $a^2$ per interior point. In particular $r\ge\lfloor E^2/a^2\rfloor$ suffices, even if the bound at an integer ratio is not minimal.

At $a=0$ the behavior is different. With no rank limit a geometric sequence of interior points approaches the reverse triangle bound. This limiting case can be proved without passing to infinite-dimensional operators.

\begin{proof}[Proof of the limit in Theorem~\ref{th:budgets}]
The amplitude $b$ and norm bound $E$ are fixed. If $E=0$ the statement is immediate. Suppose $E>0$. For a returned tensor of norm $x\le E$ the source has norm $x$ and the target has norm $\sqrt{b^2+x^2}$. Thus either error is at least
\[
     \sqrt{b^2+x^2}-x
      =\frac{b^2}{\sqrt{b^2+x^2}+x}
      \ \ge\ \sqrt{b^2+E^2}-E .
\]
Put $\rho=E/\sqrt{b^2+E^2}\in(0,1)$. Take the chain
\[
       0,\quad b\rho^r,\quad b\rho^{r-1},\quad
       \ldots,\quad b\rho,\quad b .
\]
The sum of squares of its interior entries is at most $b^2\rho^2/(1-\rho^2)=E^2$. Its squared error tends to
\[
 \lim_{r\to\infty}
 \left(b^2\rho^{2r}
       +b^2(1-\rho)^2\sum_{j=0}^{r-1}\rho^{2j}\right)
  = b^2\frac{1-\rho}{1+\rho}
  = \left(\sqrt{b^2+E^2}-E\right)^2 .
\]
The lower bound and the cycles realizing the chains give the result.
\end{proof}

For $E>0$ this limiting error is not attained by any finite chain. In fact for a chain with $k$ interior entries the cycle compares the two vectors
\[
       (0,x_1,\ldots,x_k),\qquad (x_1,\ldots,x_k,b).
\]
Equality in the reverse triangle inequality at the stated limit would require the first to have norm $E$ and be a positive scalar multiple of the second. Successively comparing entries forces every $x_j=0$, a contradiction. By \eqref{eq:scalar} this excludes attainment by any finite auxiliary, including those without an orthogonal decomposition.

\subsection{Stability at the dimension optimum}

The sharp factor in Theorem~\ref{th:metric} gives an exact identity for the loss of optimality of the singular values in the scalar problem. Suppose $s_i(C)\le r$ at one site and let $x_j,k$ be as in \eqref{eq:chain}. Write $g=b-a$. For every admissible auxiliary,
\begin{align}
 \Db(a\ds C,b\ds C)^2-\frac{g^2}{r+1}
    &\ge g^2\left(\frac1{k+1}-\frac1{r+1}\right)\notag\\
    &\quad+\sum_{j=0}^k
       \left(x_{j+1}-x_j-\frac{g}{k+1}\right)^2.
       \label{eq:stability}
\end{align}
This follows by subtracting the mean of the increments in \eqref{eq:chain}. In particular if $r\ge1$ and the excess on the left is at most $\varepsilon^2<g^2/(r(r+1))$, we must have $k=r$. Then every singular value in the increasing list obeys
\[
 \left|x_j-a-\frac{jg}{r+1}\right|
       \le \sqrt{\frac{j(r+1-j)}{r+1}}\,\varepsilon .
\]
Indeed the centered increments have sum zero. Their sum over the first $j$ places is their inner product with the indicator of that interval minus its mean. The norm of the latter vector is the displayed square-root factor. Apply Cauchy--Schwarz and \eqref{eq:stability}.

This conclusion controls the singular values of each cut used in the estimate. It does not classify all the singular vectors of a nearly optimal auxiliary. A change of bases on the two sides of one cut need not factor over the individual tensor sites.

\section{Consequences and open questions}

Three features of cancellation can now be separated. First, when linear maps are unrestricted and exact, the product-one condition has enough parameters over an infinite field. For a finite field the lost parameters can correspond to genuine failures, even if one permits arbitrary new maps on the smaller spaces. Second, for complex contractions the same product condition supports a probability measure under which the dependence of one parameter on all the others incurs a sharp one-site cost. Third, the norm and rank constraints in the metric problem measure different resources. A bound on dimension alone produces equal steps in the scalar problem, whereas a fixed norm and a vanishing initial amplitude lead to geometrically spaced steps in the large-rank limit.

The proofs leave several questions.

\begin{enumerate}
\item For fixed $q$ and $d\ge3$, what is the least possible largest auxiliary dimension for a counterexample with a prescribed nonempty set of failure degrees? The proofs give a general lower bound from \eqref{eq:necessary} and an upper bound by repetitions. Even for $J=\{1\}$ it is natural to ask how much block repetition is really needed.
\item Does the absence of a finite residue field suffice for cancellation over an arbitrary commutative ring in order at least three? The proof of Theorem~\ref{th:semi} makes simultaneous choices at finitely many maximal ideals. It gives no such construction for an infinite collection.
\item Which auxiliary tensors attain the sharp error factor for nonscalar primary data? The example at the start uses an orthogonal decomposition. The witness estimate \eqref{eq:trace} and the one-cut estimate \eqref{eq:stability} give different ways to study equality.
\item In separable Hilbert space can the tail condition \eqref{eq:tailcondition} be removed from Proposition~\ref{prop:infinite}? The question here concerns vanishing infimum for a fixed auxiliary tensor. Allowing the auxiliary to change with the required accuracy already permits the finite cycles of Theorem~\ref{th:metric}.
\end{enumerate}

\clearpage
\phantomsection


\begin{thebibliography}{99}
\bibitem{Rup}
F.~Rupniewski.
Tensor rank of the direct sum of two copies of $2\times2$ matrix multiplication tensor is 14.
\arx{2209.11040}.
\end{thebibliography}
\end{document}